\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.09in,right=1.09in,top=1.02in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,allcolors=black,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Three Width Thresholds for Polar List Decoding with Causal Linear Checks},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Finite-blocklength rate gaps under successive cancellation list decoding},
  pdfkeywords={polar codes, list decoding, dynamic frozen bits, scaling exponent, channel dispersion}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{thresholds}{Three width thresholds}
\newtheorem*{rowlemma}{Finite converse}
\newtheorem*{cellbound}{Gaussian maximum on a short interval}
\newtheorem*{splitbound}{Independent components}
\newtheorem*{powercor}{Power threshold}
\newcommand{\SC}{\Delta_{\mathrm{st}}(1)}
\newcommand{\DW}{\Delta_{\mathrm{dyn}}^{\mathrm{word}}(L_N)}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ar}{Ar{\i}kan}
\newcommand{\Co}{Co{\c{s}}kun}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\title{Three Width Thresholds for Polar List Decoding\\with Causal Linear Checks}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle
\begin{abstract}
At any fixed block error target in $(0,1)$, polar successive cancellation
list decoding with optimized causal linear checks reduces the absolute
rate gap for one word to $o(\Delta_{\rm SC})$ exactly when width $L$ diverges.
Gaps are relative to fair-input information; $\Delta_{\rm SC}$ is the optimized
static successive cancellation gap on the same schedule.
A factor $N^\rho$ is saved for some $\rho>0$ exactly when
$\log_2 L$ eventually exceeds a positive power of blocklength $N$.
The signed gap times $\sqrt N$ reaches the dispersion constant exactly when
$(\log_2 L)/\sqrt N\to\infty$.
We allow binary-input memoryless channels with nontrivial fair-input
information and arbitrary levelwise schedules of bounded polarizing
binary kernels. Scores average over the full suffix; independent fair
offsets are revealed causally. For $\log_2 L=o(\sqrt N)$ the dynamic
bounds match up to constants. At a finite positive limit $c$ of
$(\log_2 L)/\sqrt N$, Gaussian interval probabilities determine the normalized
word gap's positive excess over dispersion for prefix-stabilizing schedules.
For repeated binary \Ar{} kernels on erasure channels,
a finite cut gives the leading term as $c\to\infty$ after the blocklength
limit. At erasure probability $1/2$ this excess is asymptotic to
$e^{-4c^2}/(16\sqrt{\pi}\,c^2)$.
\end{abstract}

\section{Introduction}\label{sec:1}

A decoder must remember two unknown bits until later checks reveal them.
With room for two of four equally likely pairs, it succeeds with probability
at most $1/2$. Suppose a second, independent pair becomes uncertain only
after the first has been resolved. The peak number of possibilities is
still four, but the best chance of surviving both rounds is $1/4$.
Each reuse of the list gives the decoder another chance to lose the word.

For successive cancellation list decoding (SCL), a list of width $N$
already reduces the optimized word gap by a diverging factor, yet leaves
its scaling exponent unchanged. We ask how wide the list must be to reduce
the order of the gap, to save a power of the blocklength, and to attain
the dispersion constant.

The same interval of decisions gives a test in both directions. Given
the correct past, $f$ new check bits and a list of width $L$ distinguish
at most $2^f L$ continuations. Returning one word removes the factor $L$
on every suffix. Conversely, after a rival first differs from the truth,
each new random linear check halves its chance of survival. The three
thresholds reflect how often these interval constraints can bind together.

\subsection{Channel, code and decoding order}\label{sec:1.1}

Logarithms are to base two unless written $\ln$.
Consider a binary-input memoryless channel with a finite or standard Borel
output space. Let $C=I(X;Y)$ for a fair input and assume $0<C<1$. Write
$h_2$ for binary entropy in bits. On a binary-input memoryless symmetric (BMS)
channel $C$ equals capacity. On an asymmetric channel the benchmark is
\emph{uniform-input information} per physical use, which can be smaller
than capacity.

\paragraph{Kernel order.} At level $j$ we use the same invertible binary matrix
$A_j$ of order $2\le l_j\le B$ at every node. For independent inputs to copies
of the current channel, form the ordered column $U=A_j X$. Child $i$ observes
all outputs and $U_{<i}$. Its input is $U_i$. Each matrix is polarizing in
the sense that it cannot be made lower triangular by permuting columns. The
sequence can be arbitrary, even chosen afresh for each length. Put $P_0=1$,
$P_j=\prod_{k\le j}l_k$, $N=P_n$. We take $U=(A_1\otimes\cdots\otimes A_n)X$
in lexicographic order, first factor first, and encode by the inverse. Thus
the binary kernel of \Ar{} uses rows $(1,1),(0,1)$ for the map from transmitted
symbols to decisions. All blocklength limits are along such products
with a common order bound $B$.

\paragraph{Causal checks.} The $k$ positions in a fixed information set
$\mathcal A$ carry independent fair message bits. At any other position
the encoder imposes the equation
\[
 U_i=Z_i+\sum_{j\in\mathcal A,\ j<i}a_{ij}U_j
 \quad\text{over }\mathbb{F}_2.
\]
Zero forms give the \emph{static} class. Allowing all such forms gives the
\emph{dynamic} class. The offsets $Z_i$ are independent fair bits, independent
of the message. The encoder knows them. The decoder observes the entire
channel output $Y$ from the start but learns each $Z_i$ only at step $i$.
We average error over the offsets.
For each fixed matrix of forms, the map from the message and offsets
to $U$ is triangular and bijective. Thus $U$ is uniform on
$\mathbb{F}_2^N$.

For BMS channels the usual symmetric tie rule permits arbitrary fixed offsets
when the decoder still uses the prescribed metric and reveal order. Indeed translating $U$ by a fixed vector translates the
offsets by the corresponding differences, permutes the messages and flips
the corresponding output coordinates by the channel involution. Uniform-suffix
likelihoods are permuted at every step. Random priorities within ties respect
this translation in law. The same argument applies to any equivariant rule.
This qualification matters on asymmetric channels. For example, take
the binary kernel and freeze $U_2=f$ on the channel with $Y=0$ surely
for $X=0$ and $Y$ fair for $X=1$. The uniform-suffix SC decision for
$U_1$ is $Y_1+Y_2$ modulo two. Its success probability is $3/4$ for
$f=0$ and $1/2$ for $f=1$.

With a suitable choice of the offset string, the dynamic class represents
every affine binary linear code. Indeed transform its equations into $U$
coordinates, choose pivots from right to left, and clear each pivot from
all other equations. Each pivot is then determined by earlier nonpivots and
a constant. This observation concerns the encoder. The decoder and the offset
experiment are still prescribed as above.

\paragraph{Prefix scores.} SCL extends the surviving prefixes, imposing each frozen
constraint as it occurs. At each step it keeps the best $L$ available prefixes,
or all if fewer, ranked by
\[
 P(U_{\le i}=u_{\le i}\mid Y)
\]
in the unconstrained fair experiment, averaging uniformly over \emph{all}
later bits, including later frozen positions. To see which posterior this
ranks, let $A_i(u)$ be the string of offsets implied by a prefix $u$ through
step $i$. For the offsets $z_{\le i}$ revealed by then,
\[
 P(U_{\le i}=u\mid Y,Z_{\le i}=z_{\le i})
 \ \propto\ P(U_{\le i}=u\mid Y)\,\ind_{\{A_i(u)=z_{\le i}\}} .
\]
The normalization is over all compatible prefixes, before pruning, since
the reveals are functions of the prefix. Unless specified otherwise, ties
are broken uniformly and afresh at each step, including the final word
choice. Word decoding returns the highest-scoring final survivor. List
success means the true word survives through the last step. Word success
implies list success. The converse uses only the width, the prohibition on
restoring a discarded path and causal use of offsets. In particular it covers
a decoder that uses fewer than $L$ paths. The achievability proof works for
the specified full-width SCL.

\paragraph{Rate gaps.} Fix an error target $0<\epsilon<1$. For each
schedule, width and output criterion, let $k_{\max}$ be the largest
dimension for which a code has block error at most $\epsilon$. Set
\[
 \Delta=C-\frac{k_{\max}}N,\qquad N\Delta=NC-k_{\max}.
\]
We write $\Delta_{\mathrm{st}}(L)$ and $\Delta_{\mathrm{dyn}}(L)$ for the two
classes, marking the output criterion by a superscript when needed.
The optimization fixes the information set and all forms before
transmission. Unless we specify word or list output, estimates apply
separately to each. Width one gives SC and the two output criteria
coincide. At width one the two classes have exactly the same error
for any fixed information set. Success means that all information
decisions with the true past supplied are correct. This event uses
only the fair vector, observations and tie randomness, whose joint
law is independent of the forms.

\subsection{Three thresholds for a single returned word}\label{sec:1.2}

Let $L_N\ge1$ be integer, $\ell=\log L_N$, and put
\[
 V=\Var[-\log P(X\mid Y)],\qquad
 z_0=\sqrt V\,\Phi^{-1}(1-\epsilon),\qquad
 r_N=\frac{\DW}{\SC}.
\]
Here $X$ is one fair channel input, the posterior is evaluated at the
true input, and $\Phi$ is the standard normal distribution function.
For fair input the information density equals $1+\log P(X\mid Y)$.
Thus $V$ is its variance, the usual dispersion parameter for a symmetric
channel~\cite{ppy}. We use the fair-input benchmark throughout.
The denominator of $r_N$ is eventually positive by~\eqref{eq:40}.

\begin{thresholds}
For any allowed sequence of kernel schedules and any fixed
$0<\epsilon<1$, as $N\to\infty$,
\[
\begin{aligned}
 r_N\longrightarrow0
    &\quad\Longleftrightarrow\quad L_N\longrightarrow\infty,\\
 |r_N|\le N^{-\rho}\text{ eventually for some }\rho>0
    &\quad\Longleftrightarrow\quad
     \liminf_{N\to\infty}\frac{\log(1+\ell)}{\log N}>0,\\
 \sqrt N\,\DW\longrightarrow z_0
    &\quad\Longleftrightarrow\quad \ell/\sqrt N\longrightarrow\infty .
\end{aligned}
\]
\end{thresholds}

The first threshold concerns the ratio of two gaps; the second asks how
fast that ratio decays. The absolute value matters at $\epsilon=1/2$ and
above. The word gap
is eventually positive for $\epsilon<1/2$ at every width, whereas
$z_0<0$ for $\epsilon>1/2$. The third threshold always uses the signed gap.

The thresholds also hold if the numerator is optimized over arbitrary
public Boolean functions of earlier information bits in the checks
and arbitrary causal pruning rules of width at most $L_N$. Offsets
must still be independent and fair, and discarded paths cannot return.
Indeed the converses count possible continuations under precisely these
restrictions, while the constructions already use linear checks and
the stated SCL metric. For the absolute comparison we also use the
width-independent word converse to bound a negative gap; enlarging the
class alone would give only a one-sided comparison.

For $\ell/\sqrt N\to c\in(0,\infty)$, a fixed schedule, or one that
eventually agrees on every fixed initial segment, gives the limit $D(c)$
for the normalized word gap and $D(c)-c$ for the normalized list gap.
The Gaussian interval constraints give $D(c)>z_0$. When the initial
kernels vary freely with $N$, different subsequences can give different
curves. The word penalty still has strictly positive lower limit at each
such $c$.

\subsection{Relation to earlier work}\label{sec:1.3}

\Ar{} introduced channel polarization and successive cancellation
(SC)~\cite{arikan}. Tal and Vardy's list decoder~\cite{tv} can retain
a path after a locally unfavorable decision. The scaling analysis of
Hassani, Alishahi and Urbanke~\cite{hau} relates the SC rate gap to
the number of incompletely polarized channels. Mondelli, Hassani and Urbanke~\cite[Theorems~3 and~5]{mhu}
compare fixed terminal maximum a posteriori (MAP) lists on symmetric
channels and a fixed number of SC genie interventions on the binary
erasure channel (BEC) to their respective baselines. Their scaling
comparisons assume a scaling law for the baseline, with growing minimum
distance in the general linear-code MAP comparison. The genie can run
out of interventions. An SCL decoder can reuse its list after each check
but must survive every pruning step.

For unconstrained terminal lists on discrete memoryless channels, Tan
and Moulin~\cite[Theorem~2]{tan} obtain an additive log-list-size
allowance in the second-order rate. On a finite-output BMS channel
the corresponding normalized gap at log width $c\sqrt N$ is $z_0-c$.
Here a list of the same width must be maintained throughout. For a
prefix-stabilizing schedule its limiting normalized gap is $D(c)-c$,
with the same excess $D(c)-z_0$ as for word output. On asymmetric channels our benchmark fixes the input law.

Dynamic frozen bits give a convenient way to place linear
constraints~\cite{tm}. \Co{}, Neu and Pfister~\cite{cnp} tracked
unresolved erasures by inactivation. \Co{}~\cite[Secs.~4.2 and~4.4]{thesis}
describes the dimension of the surviving affine space and eliminates
the latest unresolved variable in the equation at a consolidation. The overflow
criterion there counts an error when the active list exceeds the
width or the final word is ambiguous. Neither event rules out a correct
guess. We compute the probability of surviving the pruning decisions,
including a possible final guess.

\Co{} and Pfister~\cite{cp}
studied the logarithm of the list size needed to approach
maximum-likelihood (ML) decoding. Their setup already includes
random linear frozen bits and the causal revelation of uniform
random constants~\cite[Sec.~II-E and Sec.~III, footnote~1]{cp}.
Fazeli, Vardy and Yao~\cite{fvy} obtained a sufficient list size in terms
of the mixing factor with a modified rule after the last frozen index.
Piao et al.~\cite{piao} separated loss of the transmitted path from
incorrect final selection. Wang et al.~\cite{wang} study path survival
under SCL. Our optimization uses the joint law of the pruning events
under the prescribed metric, with no requirement of
agreement with ML on every observation.

There is also a queueing interpretation. In a heuristic analysis of
list-sequential search, \Ar{}~\cite[slides~38--43]{queue} takes a
maximum of accumulated information deficits over divergence times.
Our interval maximum has the same structure. Here
the increments are true posterior surprisals minus the actual check
counts. The two finite bounds control the probability of losing the
word under a hard width constraint, with a separate terminal test.

For code design, dispersion approximations for concatenation with outer
codes~\cite{gb} and partial distances for product kernels~\cite{bbl}
describe different aspects of reliability. At finite length, Miloslavskaya~\cite[Sec.~III]{mil}
trades an approximate ensemble ML union bound against the maximum over
stages of an interpolated expected log-list-size score, while
Taricco~\cite[Table~II]{tar} compares designs with and without a cyclic
redundancy check at length 512. The spectrum identity of You et al.~\cite[Theorem~2]{you}
for a fixed pair of constituent codes underlies their design of polar
subcodes. Here the width is a hard constraint
at every decision and the objective is the largest dimension at the
actual error target.

The closest comparison for our denominator is the study of ordinary SC
by Peng and Wu~\cite{pw} on symmetric channels with a
single repeated kernel. Their scaling comparison concerns the small-target
limit $\lim_{e\downarrow0}\mu_e$, where $e$ denotes the error target.
They bound the binary exponent and optimize the worst-channel exponent as
the kernel order grows. Our comparison holds at each fixed target.
The order bound stays fixed, and we compare widths on the \emph{same}
channel and schedule even when the latter changes with blocklength.
We adapt the ordered-entropy and distance-one arguments of~\cite{pw}
to varying kernels and extend the observation-hiding argument of
Eriksson~\cite[Lemma~4]{erik} to predictably weighted sums. The proofs
below require neither a numerical SC exponent nor a scaling-limit hypothesis.

\subsection{How the width enters the proof}\label{sec:1.4}

At a cut of the polarization tree, each node accounts for a row of
consecutive decisions. The information needed within a row fluctuates
on the scale of the square root of its length. A list of width $L$
can absorb $\log L$ bits of excess information, so a first choice of
row length is $(1+\log L)^2$. The resulting exponent detects a power
saving (Section~\ref{sec:6}). To decide whether the ratio merely vanishes,
we also need to know how often a fluctuation can occur.

For many rows with intermediate entropy, a change of measure makes an
atypically large fluctuation likely in one row. Stopping the likelihood
ratios controls the sum of these tests despite dependence between rows.
For small lists we instead make a whole row conditionally uniform and
count paths by their ordered partial distances. This count resolves the
ratio question in Section~\ref{sec:15.3}. At the dispersion scale it is
the dependence itself that matters. The large-width construction in
Section~\ref{sec:8} leaves a question about the constant at finite normalized
width. The joint Gaussian fluctuations answer it in Sections~\ref{sec:10}--\ref{sec:12};
Section~\ref{sec:18} treats schedules that do not stabilize.

We choose the code separately for each channel, schedule, length and
width. Its description can include up to $k(N-k)$ binary coefficients in
addition to the information set. The $N-k$ fresh offsets are shared
randomness. Width counts retained paths only. We give existence
bounds with exact posterior probabilities, with no efficiency claim
for code design, likelihood evaluation, storage or arithmetic precision.
For static freezing, bounded widths give the SC order. Section~\ref{sec:17}
separates the effect of requiring local correction from the effect of
a kernel that splits into independent components. When the number
of split levels diverges, we determine the leading cost of keeping
the checks within components even with unrestricted word decoding. The optimal growing-list
order for the ordinary binary transform with static freezing is not
determined here.

\subsection{The rate exponent at a cut}\label{sec:1.5}

Write $h_v$ for the conditional entropy of the fair input at node $v$
given the output of its synthetic channel. Put $w(h)=h(1-h)$ and
\[
 W_j=\sum_{|v|=j}w(h_v),\qquad a_j=W_j/P_j .
\]
These quantities are computed on the exact channel tree. They are independent
of code design and list width. A cut at depth $t$ has $p=P_t$ nodes, each
accounting for a consecutive block of $m=N/p$ decisions. For $\ell=\log L$
let $m_*$ be the \emph{largest} available suffix product at most $(1+\ell)^2$
and $t_*$ its cut. In particular, suffix sizes range from $1$ to $N$ and
consecutive sizes differ by a factor of at most $B$.

\begin{theorem}[The rate exponent]\label{th:1}
For fixed $\epsilon$, if $\ell=o(\sqrt N)$, then for all sufficiently large lengths
\begin{equation}\label{eq:1}
 c\,\frac{a_{t_*}}{\sqrt{m_*}}
 \ \le\ \Delta_{\mathrm{dyn}}
 \ \le\ C_1(1+\log N)^s\,\frac{a_{t_*}}{\sqrt{m_*}},\qquad
 \Delta_{\mathrm{dyn}}\le\Delta_{\mathrm{st}}\le C_1(1+\log N)^s a_n .
\end{equation}
Constants depend only on the starting channel, $B$ and $\epsilon$. In fact
the lower bound holds when $N/(1+\ell)^2$ exceeds a sufficiently large constant.
\end{theorem}

For $j>0$ set $\alpha_j=-\log a_j/\log P_j$. We record three consequences.

\begin{itemize}
\item If $1+\log L=N^{o(1)}$, both classes satisfy $-\log\Delta/\log N=\alpha_n+o(1)$.
This includes SC, every fixed list and every polynomial list. They have the
same lower and upper scaling exponents at \emph{every} fixed error target.
\item If $1+\log L=N^{\beta+o(1)}$ with $0\le\beta<1/2$, then
\begin{equation}\label{eq:2}
 \frac{-\log\Delta_{\mathrm{dyn}}}{\log N}
 =\beta+(1-2\beta)\alpha_{t_*}+o(1).
\end{equation}
For a fixed infinite schedule with $\alpha_j\to1/\mu$, the reciprocal scaling
exponent becomes $\beta+(1-2\beta)/\mu$. For $\beta>0$, the improvement
over SC by a power follows directly from~\eqref{eq:1}, even when
$\alpha_j$ fails to converge.
\item There is a fixed $d>0$ such that the fraction of nodes with $d\le h_v\le1-d$
is comparable to $a_j$, uniformly in $j$. Also $a_j$ lies between positive
multiples of $P_j^{-1/2+\eta}$ and $P_j^{-\eta}$ for some $\eta>0$. Thus
the exponent in \eqref{eq:1} directly measures polarization.
\end{itemize}

The pointwise scaling exponent is $\log N/(-\log\Delta)$
once the gap is positive and less than one. Its upper limit is also $\inf\{\mu>0:\Delta=O(N^{-1/\mu})\}$
by taking logarithms and allowing a strict slack in the power. Sections~\ref{sec:2}--\ref{sec:6}
prove Theorem~\ref{th:1}. We use $a\asymp b$ for two inequalities up to fixed
positive factors. In estimates below, $\mathsf C$ denotes a positive constant
that may vary from line to line. The letter $C$ continues to denote fair-input
information.

Two finer choices of cut determine the
order of the gap, including logarithmic factors. Put $R=\ln(eN)$.
For $\ell\ge A_0 R$ with $A_0$ sufficiently large and $\ell=o(\sqrt N)$, Theorem~\ref{th:6} uses a shorter suffix of size
comparable to $\ell^2/\ln(e+N/\ell^2)$. At the corresponding depth $t$
the deficit in bits is of order $\ell W_t$.

For $\ell=O(R)$, take $b=\max(1,\lfloor\ell\rfloor)$ and the smallest
suffix of size at least $b$. Theorem~\ref{th:8} gives a deficit of order
$bH_t^*(\max(1,R/b))$ at this cut. The count $H_t^*$
weights paths by the entropy mass at their starting depth. It includes
paths that leave the central entropy range but do not reach the
reliability needed to decode the rest of the block. For SC, this
specializes to $H_n^*(R)$.

\section{Information bounds on intervals and cuts}\label{sec:2}

An interval may use the list once, regardless of its length. Disjoint intervals
may each use it again. To quantify this observation, in the full fair experiment
let the surprisal $S_i$ be $-\log P(U_i\mid U_{<i},Y)$ evaluated at the truth.
Write $S_I=\sum_{i\in I} S_i$ and let $f_I$ count frozen positions in $I$.
All conditional probabilities are taken on their support. A zero-score
prefix and all its descendants have zero mass and may be ignored.
Let $G$ denote success under the chosen criterion.
For pairwise disjoint intervals of consecutive positions $I_1,\ldots,I_r$,
\begin{equation}\label{eq:3}
 \Pr\{G,\ \textstyle\sum_j S_{I_j}\ge\sum_j f_{I_j}+r\ell+x\}
 \le 2^{-x}.
\end{equation}
A terminal interval ending at $N$ can omit its $\ell$ for word success.

The strings retained by the decoder define a comparison measure on each
interval. Fix the outputs and an independent seed for the decoder. Given
the true past at the start of an interval
there are $2^{f_I}$ possible new offset strings. For each, at most $L$ interval
strings extend that past in the list at the end. The true earlier offsets
follow from the past. Replace each interval conditional law by a uniform
law on these eligible strings, using an arbitrary distribution if empty.
Proceed in chronological order, keeping the original conditionals elsewhere
and extending them arbitrarily on null pasts. On success the original path probability
divided by the new one is at most $2^{\sum f_I+r\ell-\sum S_I}$. Summing
proves \eqref{eq:3}. The terminal winner gives one eligible string per offset
string. This proof also works when the forms are fixed public nonlinear functions
of earlier bits.

The common kernel at each level lets us regroup the $N$ channel uses into
$m$ independent columns of length $p$. The first $t$ factors act separately
in each column, producing ordered rows. The remaining factors act by an
invertible suffix transform within each row. Earlier
complete rows determine all their pre-suffix values. Hence the true surprisal
of complete row $i$ is
\begin{equation}\label{eq:4}
 S_{\mathrm{row}\ i}=\sum_{b=1}^m X_{ib},\qquad
 X_{ib}=-\log P(\widetilde U_{ib}\mid \widetilde U_{<i,b},Y_b),\qquad \E X_{ib}=h_i,
\end{equation}
where $\widetilde U$ denotes the array before the suffix transform and $Y_b$ the observations in column
$b$. Columns are independent. Rows within a column generally are dependent.
This also proves the node interpretation at every depth and $\sum_i h_i=p(1-C)$.

\subsection{A variance estimate and its weighted form}\label{sec:2.1}

We adapt the observation-hiding proof of Eriksson~\cite[Lemma~4]{erik}, extending
it here to the fair asymmetric experiment and predictable column weights.
For any single column of length $p$ and fixed $0\le c_i\le H$,
\begin{equation}\label{eq:5}
 \Var\Big(\sum_i c_i X_i\Big)\le16pH^2 .
\end{equation}
For an indicator of a subset $D$, hide physical observation $Y_j$ and write
$P_i,Q_i$ for the realized step probabilities with and without it. Set $B_D=\sum_{i\in D}\log(P_i/Q_i)$.
Replacing just the conditionals in $D$ gives $\E(2^{-B_D}\mid Y)\le1$:
the replacement law may give mass to paths outside the original support. Moreover
$2^{B_D+B_{D^c}}=2P(X^{\mathrm{phys}}_j\mid Y_j)\le2$ by independence and
invertibility. Thus each tail of $B_D$ beyond $[-s,1+s]$ is at most $2^{-s}$
for $s\ge0$, giving $\E B_D^2\le1+4/\ln2+4/(\ln2)^2<16$ by integration.

With $Y_j$ hidden the sum of the reduced surprisals on $D$ is a function
of the other independent input-output pairs alone. Flipping the hidden input
translates the ordered bits by a fixed vector and preserves the reduced posterior
because the hidden input is fair. Consequently the $j$th martingale difference
upon revealing the independent pairs in order is the same for the original
sum and $-B_D$. Its squared norm is at most $\E B_D^2$. Orthogonality proves
\eqref{eq:5} for indicators. Integrate the indicators of $\{i:c_i>u\}$ over
$0\le u\le H$ and use the triangle inequality in centered $L^2$. For weights
chosen from earlier complete columns, condition on those columns first.
Then \eqref{eq:5} bounds the conditional second moment of the centered sum
$\sum_i c_i(X_i-h_i)$ in the next column.

For a single binary surprisal $X$ of mean $h$, we will use
\begin{equation}\label{eq:6}
 \Var X\ge w(h),\qquad \E X^2\le9,\qquad
 \E X^3\le41.
\end{equation}
Indeed $\Pr(X>u)\le2^{1-u}$ gives the upper bounds by integration. To see
$\E X^2\ge h$, condition on the posterior parameter $p$. Multiplying the
difference by $(\ln2)^2$ gives $g(p)=F(p)+F(1-p)$ with $F(x)=x(\ln x)^2+(\ln2)x\ln x$.
Here $g(0)=g(1/2)=g'(1/2)=0$ and
\[
 p(1-p)g''(p)=2+\ln2+2[(1-p)\ln p+p\ln(1-p)] .
\]
The right side increases strictly from $-\infty$ to $2-\ln2$ on $(0,1/2]$.
Convexity on the last part and concavity on the first give $g\ge0$. Reflection
completes the proof.

\section{A converse from simultaneous row fluctuations}\label{sec:3}

The next bound tests many rows at the same cut. If a row carries
too many information bits, an upward fluctuation in its surprisal
can exhaust the list. If most rows carry fewer bits, the remaining
intervals must carry the excess. This argument uses no polarization
assumption.

Consider any $d_0$ rows at the cut with $w(h_i)\ge v>0$. Write $k_i$ for their
individual information counts, $D_i=m(1-h_i)-k_i$, and $D=NC-k$ for the total
deficit. The notation $D_i$ here refers to rate deficits only.

\begin{rowlemma}
Take $0<b\le\sqrt m$, $q=bv/4$, $H>1$, and $\ell\le q\sqrt m/8$. If $D\le d_0 q\sqrt m/4$
and $d_0\ge1$, the success probability is at most the larger of
\begin{equation}\label{eq:7}
\begin{aligned}
 &\frac{50}{4q^2}+\exp(9b^2/2)2^{(\ell-q\sqrt m)/2}
       +\frac{\exp(9b^2)}H+\frac{8bH\sqrt p}{d_0},\\
 &\frac{16\cdot32^2 p}{d_0^2 q^2}+2^{-d_0 q\sqrt m/32}.
\end{aligned}
\end{equation}
\end{rowlemma}

\begin{proof}
We first identify the rows where a moderate fluctuation can exhaust the
list. Call a chosen row crowded if $D_i<q\sqrt m$ and let $A$ be the set
of crowded rows. In each such row we make this fluctuation likely by
tilting the independent columns with the nonnegative mean-one product
\[
 T_{ij}=\prod_{b'=1}^j \left(1+\frac b{\sqrt m}(X_{ib'}-h_i)\right).
\]
Write $T_i=T_{im}$. Then $\E T_i^2\le\exp(9b^2)$. Under the law with density
$T_i$, the row sum has mean at least $mh_i+4q\sqrt m$ by \eqref{eq:6}, and
variance at most $50m$ since the tilted second raw moment per column is at
most $9+41$. Its probability of being below $mh_i+2q\sqrt m$ is at most $50/(4q^2)$.
Above that threshold, \eqref{eq:3} on the original law gives $\Pr(G,\ S_{\mathrm{row}\ i}\ge mh_i+2q\sqrt m)\le 2^{\ell-q\sqrt m}$
since $f_i=mh_i+D_i$. Cauchy--Schwarz gives the first two terms of \eqref{eq:7}
as an upper bound for $\E[T_i\ind_G]$.

The dependence between rows prevents us from multiplying their
success probabilities. Instead we stop each likelihood ratio the first
time it reaches $H$ or at the final column, and write
$T_i'$ for the stopped value. The mean is one and the second moment at most
$\exp(9b^2)$ by conditioning at the stopping time. On the event of a hit, $T_i'\ge H$, and otherwise $T_i'=T_i$. Thus
\[
 \E[T_i'\ind_G]\le \E[T_i\ind_G]+\frac{\E[(T_i')^2]}{H}
 \le \E[T_i\ind_G]+\frac{\exp(9b^2)}{H}.
\]
If $\tau_i$ is the stopping time, the increment of $\sum_{i\in A}T_i'$ in
column $j$ weights $X_{ij}-h_i$ by $b/\sqrt m$ times
$T_{i,j-1}\ind_{\{\tau_i\ge j\}}$, with $T_{i,0}=1$. This last factor
is predictable and at most $H$; the value at the hit need not be.
By \eqref{eq:5} and orthogonality the total variance is at
most $16p b^2 H^2$. Therefore
\[
 |A|\Pr(G)\le\sum_{i\in A}\E[T_i'\ind_G]+4bH\sqrt p .
\]
This proves the first bound if $|A|\ge d_0/2$.

If crowded rows are in the minority, the excess information lies outside
the $g=d_0-|A|\ge d_0/2$ chosen uncrowded rows. The remaining
rows form at most $g+1$ runs. Their mean surprisal exceeds their frozen count
plus $(g+1)\ell$ by at least
\[
 gq\sqrt m-D-(g+1)\ell\ \ge\ d_0 q\sqrt m/16.
\]
Here $7d_0/16-d_0/4-1/8\ge d_0/16$ for $d_0\ge1$. The remaining set cannot
be empty under this inequality. Apply \eqref{eq:5} on the full length and
Chebyshev with half this margin, then \eqref{eq:3} on the runs with the other
half. This gives the second bound.
\end{proof}

Whenever $d_0\ge c_0 W_t$ and $W_t/\sqrt p\to\infty$, choose $b$ large for
fixed target success $1-\epsilon$, then $H$ large, then a sufficiently large
constant $K$ and the smallest available $m\ge K(1+\ell)^2$. Both expressions
in \eqref{eq:7} are strictly below the target once $p$ is large. Thus $N\Delta\ge c\sqrt m W_t$.
Section~\ref{sec:4} verifies the hypotheses. The key cost is $\sqrt m$ per
central row even when a list can be recycled arbitrarily often.

\section{The distribution of polarization mass}\label{sec:4}

We need to count nodes whose entropy stays away from zero and
one, uniformly as the kernel changes. The ordered-entropy comparison
and the argument for children of partial distance one follow Peng and
Wu~\cite{pw}. We give the details for both ends of the channel space
and for every segment of the schedule.

\subsection{A binomial bound on every subtree}\label{sec:4.1}

The erasure channel gives a useful extremal comparison even when the
original channel is noisy. For $r$ independent copies of any fair binary
channel of entropy $h$ and any invertible binary transform, the vector of ordered conditional entropies
is majorized by $(\Pr(K\ge i))_{i=1}^r$ for $K\sim\mathrm{Bin}(r,h)$. Indeed,
to bound a sum of $k$ entries drop from each conditioning set all preceding
indices outside the selection. The resulting sum is $H(MX\mid Y)$ for the
selected rows $M$.

Replace one channel at a time by a BEC of entropy $h$. For a nonzero column
$c$ of $M$, condition on the other outputs and on the coset of the other
summands modulo $\{0,c\}$. The coset entropy is unchanged. The residual entropy
is $h_2(a+(1-2a)p)$ for some fixed $a$, with $p$ the posterior parameter
of the coordinate being replaced.

This expression is convex in $h_2(p)$. For $u=|1-2a|$, $s=|1-2p|$, its derivative
is $u\operatorname{atanh}(us)/\operatorname{atanh}(s)$. The ratio is nonincreasing
in $s$ by pairing powers in the derivative of the quotient of series, whose
coefficient ratios are $u^{2k+1}$. Continuity includes endpoints. The chord
bound thus gives the erasure replacement as an upper bound. Finally the erased
columns have rank at most $\min(k,K)$, and equality of totals follows from
invertibility.

By concavity of $w$, the sum of daughter weights is at least
\begin{equation}\label{eq:8}
 \sum_i \Pr(K\ge i)\Pr(K<i)=\tfrac12\E|K-K'|,
\end{equation}
with $K'$ independent. Write $x=w(h)$. The difference walk takes steps $1,-1,0$
with probabilities $x,x,1-2x$. Its expected absolute value increases by $2x$
times the current probability of zero. The latter is the average over $[0,2\pi]$
of $(1-2x+2x\cos u)^j$ after $j$ steps, hence minimized at $x=1/4$. There
it equals $(2j)!/(4^j(j!)^2)$. Consequently the sum of child weights is at least $g_r x$
where
\[
 g_r=\sum_{j=0}^{r-1}\binom{2j}j4^{-j}=2r\binom{2r}r4^{-r}.
\]
Here $g_1=1$ and $g_{r+1}/g_r=1+1/(2r)>\sqrt{1+1/r}$. Applying this level
by level gives, for some $\eta_0>0$ depending only on $B$,
\begin{equation}\label{eq:9}
 (P_t/P_j)^{1/2+\eta_0} W_j\le W_t\le (P_t/P_j) W_j
 \quad (j\le t).
\end{equation}
The upper bound follows from Jensen's inequality. If $rx\ge1$, \eqref{eq:8} is at least $\sqrt{rx}/4$.
Indeed for $Z=K-K'$, $\E Z^2=2rx$, $\E Z^4\le2rx+12(rx)^2$, and $\E|Z|\ge(\E Z^2)^{3/2}/\sqrt{\E Z^4}$.
We will use this last bound on entire subtrees, with no restriction on $r$.

\subsection{Parameters at the two endpoints}\label{sec:4.2}

Near zero entropy we track the overlap of the two output laws. Near one
we track how much of the input sign can be predicted. For a channel of
entropy $h$ let $R=\E[(-1)^X\mid Y]$, $z=\E\sqrt{1-R^2}$ and $u=\E R^2$. Then
\begin{equation}\label{eq:10}
 z^2\le1-u\le h\le z,\qquad u/(2\ln2)\le 1-h\le u.
\end{equation}
The capacity bounds follow from the entropy series $1-h_2((1-r)/2)=\sum_{k\ge1} r^{2k}/[(\ln2)2k(2k-1)]$,
whose coefficients sum to one. The upper bound $h\le z$ follows from convexity
of $h_2((1-\sqrt{1-s^2})/2)$ in $s$ and its endpoint values. Its second derivative
is $(\operatorname{atanh}r-r)/(r^3\ln2)$ for $r=\sqrt{1-s^2}$. Cauchy--Schwarz gives the remaining inequality.

For either parameter $x=z$ (good end) or $x=u$ (bad end) and each kernel
of order $l$, there is a designated set of $D_x\in[1,l-1]$ children with
the following properties, with $K_0$ uniform in the bounded orders.
\begin{enumerate}
\item All satisfy $x^l\le x_i\le K_0 x$. Designated children have $x_i\ge x$.
Other children have $x_i\le K_0 x^2$.
\item One designated child has $x_i\ge(5/4)x$ for sufficiently small $x$.
\item One child has $x_i=x^r$ for some $2\le r\le l$.
\end{enumerate}

For $z$, let $d_i$ be the minimum Hamming weight of a vector annihilated
by earlier rows and paired to one by row $i$. These are the ordered partial
distances in our transform convention~\cite{ksu}. Then $z^{d_i}\le z_i\le 2^l z^{d_i}$.
For a fixed past the two input laws mix the output laws from two equal-size
cosets. Pair the words across cosets by a minimizing difference. Concavity
of the overlap gives the lower bound. Expanding the square root of the product
of mixture sums into an upper bound by all cross square roots gives the upper
bound, since each difference occurs as often as the coset size. Each pair
overlap is $z$ raised to its Hamming distance by independence. This calculation
requires no output symmetry.

Designate the rows at which some column first becomes nonzero. They are exactly
$d_i=1$. If all rows were designated the matrix would be lower triangular
after column permutation. Some designated row has two such columns. Reveal
all other physical inputs for this row. It now observes a parity through
two copies. Revealing more can only reduce overlap. The two pointwise overlaps
$s,t$ give parity overlap $\sqrt{s^2+t^2-s^2t^2}$, separately convex, so
$z_i\ge z\sqrt{2-z^2}$.

Finally, look at the last column of the encoding matrix $A^{-1}$. If of weight
one, clear its coordinate from earlier columns by adding this column, which
changes only the last decision by a function of the known past. The coordinate
separates off. Continue until the last column has weight $r\ge2$. Exhausting
all columns would imply triangularity. The last remaining decision has overlap
$z^r$ by the paired-word calculation.

For $u$, designate row $i$ if the span of rows through $i$ first acquires
some coordinate vector there. If this happens at every row, the growing spans
are coordinate spaces and again the matrix is triangular up to column permutation.
A newly acquired coordinate is bit $i$ up to a known past shift. Projection
onto its own observation gives $u_i\ge u$. At a row acquiring two coordinates
the past reveals their parity. With independent signed posteriors $R_1,R_2$
and physical signs $\sigma_1,\sigma_2$, the estimator $R_1+\sigma_1\sigma_2 R_2$
for $\sigma_1$ has inner product $2u$ with it and second moment $2u+2u^2$.
Conditional expectation and Cauchy--Schwarz give $u_i\ge 2u/(1+u)$, with
zero interpreted by continuity.

Ignoring the past gives $u_i\ge u^l$ by the product formula for a parity.
Conservation and \eqref{eq:10} give $u_i\le 2l u$. At a nondesignated row
split off the previously acquired coordinates from the prefix span through
$i$ by clearing them from a complementary basis. They are independent of
the remaining coordinates given the observations. The entropy deficiency
of this remaining basis dominates $1-h_i$, since the acquired coordinates
were already available before the row. Its span contains no unit vector.
For a conditional law $p$ on $s$ bits the deficiency relative to uniform
is at most $(2^s\sum p^2-1)/\ln2$ by $\ln a\le a-1$. By expanding in parity
characters the numerator is the sum of squares of the nonconstant parity
biases. Their expectations after squaring are $u^{\mathrm{wt}(a)}$ for the
corresponding nonzero physical forms $a$, all of weight at least two. This
proves $u_i\le 2^{l+1}u^2$.

Finally strip off initial rows that become single coordinates after clearing
earlier coordinates. The first remaining row has weight $r\ge2$ on untouched
coordinates, so $u_i=u^r$. This proves all three assertions.

\subsection{Uniform control under changes of kernel}\label{sec:4.3}

When kernels vary, a fixed loss at every change of kernel could alter
the exponent. We therefore seek a single comparison constant for an
entire segment. Here $T_A$ denotes a \emph{sum} over children. For each end $x$
there is $\delta>0$ such that on every segment $j+1,\ldots,t$,
\begin{equation}\label{eq:11}
 W_t\ge c\,W_j\prod_{k=j+1}^t(D_x(A_k)+\delta).
\end{equation}
The extra growth comes from the power child near the cutoff and from a
designated child farther out. To see both effects, let $y=-\ln x$,
$K=\ln K_0$, and consider
\[
 f(y)=e^{-y/Y}\min(1,(y/Y-1)_+)
\]
with large fixed $Y$, zero at infinity. For $Y\le y\le3Y$, designated children
have $y-K\le y_i\le y$ and lose at most $2K/Y$ each by Lipschitz continuity.
The power child has $2Y\le y_i\le3BY$, giving at least $e^{-3B}$. For $y>3Y$,
designated children lie on the decreasing portion, one gaining a factor at
least $(5/4)^{1/Y}$. Thus, choosing $Y$ large, $T_A f\ge (D_x+3\delta)f$
for a common $0<3\delta<1$. This is the distance-one argument applied separately
at each end.

To compare this test with entropy mass we need compact support. For
$0<a<1/Y$ so small that $D_x K_0^a<D_x+\delta/2$ for every kernel, let $g=x^a \ind_{\{y\ge Y_1\}}$
with $Y_1>3BY$ sufficiently large. For $y\ge Y_1$ property 1 gives $T_Ag\le(D_x+\delta)g$.
For $y<Y_1/B$ no child enters the support. On the intermediate compact interval
$f$ is bounded below. Hence
\[
 T_Ag\le (D_x+\delta)g+C_2 f .
\]
With sufficiently small $\theta>0$, $\phi=(f-\theta g)_+$ satisfies $T_A\phi\ge(D_x+2\delta)\phi$.
Indeed subtract the two inequalities where the difference is positive and
use nonnegativity elsewhere. Since $a<1/Y$ the support stays away from both
endpoints. In particular $\phi\le C_3 w(h)$ by \eqref{eq:10}. No continuity
at the cutoff is required.

For a starting channel in any fixed compact entropy window, $y$ is bounded
above and away from zero by \eqref{eq:10}. Increase $Y$ at the outset to
exceed this upper bound. Following the power child at each step first reaches
$[2Y,2BY]$ in a uniformly bounded number of steps. There $\phi\ge e^{-2B}$.
Iterating the lower test from this descendant proves \eqref{eq:11} for one
starting node in that window, absorbing the bounded initial factors into
$c$. For a shorter segment use \eqref{eq:9}.

To specify the window without circularity, first require $3\delta<1/2$. For
$h$ sufficiently close to either endpoint, independently of all test parameters,
\[
 \sum_i w(h_i)\ge(l-1/2)w(h).
\]
Indeed with $r=\min(h,1-h)$ the distances of children to that same endpoint
sum to $lr$, each at most $lr$, giving a lower bound $lr-l^2r^2$. This
fixes the complementary compact window first. Outside it the last inequality dominates
$(D_x+\delta)w(h)$. Apply the compact-window result at first entry to the
window and the one-step inequality until entry, or to the end if entry never
occurs. Formally, backward induction uses the same $c\le1$ at every node,
since outside the window one sums the inductive lower bounds. Summing over
starting nodes gives \eqref{eq:11}.

Now take an even smaller $a'>0$ and larger $Y_2$. For $g'=x^{a'}\ind_{\{y\ge Y_2\}}$ the same estimates give
\[
 T_A g'\le (D_x+\delta/2)g'+C_4 w(h).
\]
Iterate, using \eqref{eq:11} to compare each earlier $W_j$ with $W_t$. The
ratios $(D_x+\delta/2)/(D_x+\delta)$ are bounded strictly below one. The
initial term is absorbed since $W_0>0$. Hence $\sum_{|v|=t}g'_v\le C_5 W_t$
for both ends. Near each end $w(h)\le x$, and $x$ tends uniformly to zero
there by \eqref{eq:10}. Choosing a small fixed $d>0$ gives
\begin{equation}\label{eq:12}
 \sum_{\substack{|v|=t\\d\le h_v\le1-d}} w(h_v)\ge W_t/2.
\end{equation}
In particular the central count lies between $2W_t$ and $W_t/[d(1-d)]$.

Finally a central node has a child whose entropy exceeds $h$ by a uniform
positive amount, namely the two-column parity row from the good-end argument.
Its entropy is at least the parity entropy after all other inputs are revealed.
With $m_k=\E R^{2k}$ and the positive series coefficients $c_k$ in \eqref{eq:10},
that excess is $\sum_k c_k(m_k-m_k^2)\ge c_1u(1-u)$, uniformly positive by
\eqref{eq:10}. Since $lw(h)-\sum w(h_i)=\sum(h_i-h)^2$, \eqref{eq:12} gives
$a_{j+1}\le(1-\kappa)a_j$ for a fixed $\kappa>0$. Together with \eqref{eq:9}
this proves the claimed two power bounds.

\subsection{Static freezing at the SC scale}\label{sec:4.4}

Static freezing will suffice at every width if the selected leaves are
reliable enough to win each prefix decision outright. To estimate how
much capacity this costs, for $y=-\ln z$ consider $g_0=y^{-s}\ind_{\{y\ge Y_3\}}$,
zero at infinity. For large $s$ then large $Y_3$,
\[
 T_Ag_0\le(D_z+\delta/2)g_0+C_6 w(h).
\]
Indeed on the tail $y_i\ge y-K$ for designated children and $y_i\ge2y-K$
otherwise. The ratio is bounded by $D_z(1-K/Y_3)^{-s}+B(2-K/Y_3)^{-s}$. Elsewhere
use the compact intermediate range as before. Equation \eqref{eq:11} now
gives $\sum g_0\le C_7 W_n$. Select every leaf with $z\le N^{-4}$. On omitted
leaves $1-h\le C_8(w(h)+(1+\ln N)^s g_0)$ by \eqref{eq:10} and $y<4\ln N$.
Since the leaf capacities sum to $NC$, for an information set $\mathcal A$
we have the identity
\[
 NC-|\mathcal A|=\sum_{i\notin\mathcal A}(1-h_i)-\sum_{i\in\mathcal A} h_i .
\]
Dropping the last sum proves the static upper bound on the gap.

Why does this set also work with pruning? At stage $j$, given the outputs
and offsets through $j$, the prefix scores rank the compatible prefixes
by posterior mass. The mean error of the best prefix is at most the sum, over selected
indices through $j$, of the bit error probabilities with the correct
past supplied. This follows by trying ordinary SC and considering its
first error. Each bit error is at
most $z/2$. If the true prefix has mass greater than $1/2$ at every stage,
it always survives and wins. Given the observations the probability the true
prefix has mass at most $1/2$ is at most twice the conditional MAP error.
Summing over stages gives word error at most
$2N\cdot N N^{-4}/2=N^{-2}$ for every width, and list error is no larger.
This avoids any assumption of monotonicity in list width.

\section{Achievability with causal linear checks}\label{sec:5}

We need enough checks to control deviations on \emph{all intervals}.
Reserving checks separately for each row would waste many of them on
long stretches of very good or very bad channels. We instead allocate
checks to whole subtrees. The binomial estimate~\eqref{eq:8} bounds
the cost of each allocation by the sum of weights at a single cut.

\subsection{Finite error bounds from interval discrepancies}\label{sec:5.1}

A rival first differs from the true path at an information position.
The checks from that position onward are the only ones that can exclude
it. For fixed frozen positions and an interval starting at information, write
\[
 B_{ij}= S_{[i,j]}-f_{[i,j]},\qquad
 M=\max_{i\le j} B_{ij},\qquad M_f=\max_i B_{iN}
\]
where both maxima restrict $i$ to information positions. Empty maxima are
$-\infty$. Their joint law in the fair experiment depends only on
the frozen positions, channel and transform. Let $e_{\mathrm{opt}}$ be the
smallest word error over dynamic forms for these positions. For every $T>0$,
\begin{equation}\label{eq:13}
\begin{aligned}
 e_{\mathrm{opt}}&\ge\Pr\{M>\ell+T\ \text{or}\ M_f>T\}-(N^2+N)2^{-T},\\
 e_{\mathrm{opt}}&\le\Pr\{M>\ell-T\ \text{or}\ M_f>-T\}+(N^2+N)2^{-T}.
\end{aligned}
\end{equation}
For list error use the minimum list error in place of $e_{\mathrm{opt}}$
and drop $M_f$. The lower bound follows from~\eqref{eq:3} by a union bound and also applies to static codes.

For the upper bound choose every coefficient independently fair, as in the
random dynamic-frozen ensemble of \Co{} and Pfister~\cite{cp}. In the full
fair experiment the true vector and channel outputs are independent of the
forms. Condition on that vector and the outputs, determining the offsets
once the forms are chosen. For a competitor first diverging at information
position $i$ and reaching $j$, each frozen equation in $[i,j]$ passes with
probability $1/2$, independently, since the earlier information difference
is nonzero. There are at most $2^{S_{[i,j]}}$ competitors of score at least
the truth sharing the past through $i-1$, by summing conditional path probabilities.
Thus the expected number of compatible such competitors first diverging there
is at most $2^{B_{ij}}$.

At first pruning of the truth there are at least $L$ such competitors in
total at that stage. At a final wrong selection with truth present there
is at least one. Summing expectations over first divergences and stages and
applying Markov on the good event gives \eqref{eq:13}. Averaging fixes one
matrix of forms for the chosen criterion. No assertion about typicality or independence of two competing
paths is needed.

\subsection{A deterministic choice of the positions}\label{sec:5.2}

The construction covers large fluctuations on whole subtrees and reserves
some checks for the final word decision. At a cut $t$ with suffix length $m$
the two allowances are specified by
\[
 T=\lceil\log(64N^3/\epsilon)\rceil,\quad
 A=32T^2,\quad
 J=2B(n+1),\quad Q=JA\sqrt m+1+T,\quad K=\lceil Q+T\rceil .
\]
We show that for $\ell\ge Q+T$ a dynamic code of word error at most $\epsilon$ exists with
\begin{equation}\label{eq:14}
 NC-k\le 4A(n+1)\sqrt m\,W_t+K .
\end{equation}

We first control complete nodes. A node of length $s=N/P_j$ and
entropy $h$ has $S_v$ distributed as the sum of $s$ independent binary surprisals
of mean $h$ by \eqref{eq:4}. With probability at least $1-\epsilon/2$ simultaneously,
\begin{equation}\label{eq:15}
 S_v\le sh+A\max(1,\sqrt{s w(h)})\quad\text{for all nodes},\qquad
 S_I\le |I|+T\quad\text{for all intervals}.
\end{equation}
Truncating each summand at $T$ permits a variance estimate that improves
near either entropy endpoint. The total probability of a truncation
is at most $(n+1)N2^{1-T}$. The truncated variance is at most $36T^2 w(h)$.
For $h\le1/2$ use the second moment bound $Th$. Otherwise center at one.
Given the posterior bias $R$, when $|R|\le1/2$ each deviation is at most
$3|R|$ by the logarithm derivative. When $|R|>1/2$ use $T\le2T|R|$. Now \eqref{eq:10}
bounds the expected square by $18T^2(1-h)$.

The one-sided Bernstein bound for bounded independent centered summands,
with variance sum $v$, is $\exp[-a^2/(2v+2Ta/3)]$ at deviation $a$. It follows
by expanding the exponential, bounding moments of degree $k\ge2$ by $T^{k-2}$
times the second moment, using $k!\ge2\cdot3^{k-2}$, and choosing parameter
$a/(v+Ta/3)$ (zero variance is trivial). With $a=A\max(1,\sqrt{s w(h)})$
this is at most $2^{-T}$. Truncation only decreases the mean. For a general
interval, condition on its past and observations. There are at most $2^{|I|}$
strings so $\Pr(S_I>|I|+T)\le2^{-T}$. There are at most $2N$ nodes and $N^2$
intervals, proving \eqref{eq:15}.

Each leaf initially carries a real charge equal to its entropy. Each
node of length $s$ for which $s w(h)\ge m$ distributes an additional
$A\sqrt{s w(h)}$ evenly among its leaves. Such a node is above the cut.
Its $r=s/m$ descendants at the
cut have total weight at least $\sqrt{r w(h)}/4$ by \eqref{eq:8} since $r w(h)\ge1$.
The total additional charge per level is thus at most $4A\sqrt m W_t$. At
each scale only the two boundary parents can have partial intersection with
an interval, and each contributes at most $B$ children. Thus at most $J$
maximal complete nodes are needed to partition the interval. On \eqref{eq:15}
the interval surprisal is at most its charge plus $JA\sqrt m$, since all
larger deviations were paid for and the sum of leaf entropies in any complete
node is $sh$.

Rounding must respect the limit of one check per position. For cumulative
charge $a(j)$ through leaf $j$, let $F(0)=0$ and
\[
 F(j)=\min(F(j-1)+1,\lfloor a(j)\rfloor).
\]
We freeze precisely where $F$ increases. The increments belong to $\{0,1\}$, and $F(j)\le a(j)$.
An interval $[i,j]$ beginning at an information position has a last information
position $r$. Then $F(r)=\lfloor a(r)\rfloor$, so the frozen count through
$[i,r]$ covers the charge there up to one unit. The entirely frozen tail
$[r+1,j]$ costs at most $T$ extra by the second bound in \eqref{eq:15}. Thus
every $B_{ij}\le Q$. This tail step is needed because a single position cannot
carry two checks.

For word output we convert the last $K$ information positions to frozen ones, or all
if fewer. For remaining information starts the interval discrepancies can
only decrease and the terminal ones decrease by $K$. Now \eqref{eq:13} gives
the required word error. The bound on total charges plus the last $K$ changes
gives \eqref{eq:14}. The coefficients for the final frozen set are chosen
only after this rounding procedure.

\section{Scaling exponents from cut bounds}\label{sec:6}

The converse and the construction use different row lengths. Their
ratio costs at most a logarithmic power, which is why the cuts give the
same exponent. By \eqref{eq:9} and \eqref{eq:12}, the central count at any cut is at least
$2W_t\gg\sqrt p$ as $p\to\infty$, so \eqref{eq:7} applies with $v=d(1-d)$. For the
converse the selected suffix $m$ from Section~\ref{sec:3} lies between $m_*$
and a fixed multiple of $m_*$. Indeed consecutive suffix products have ratio
at most $B$. By \eqref{eq:9}, $\sqrt m W_t\ge c'\sqrt{m_*}W_{t_*}$, so the
lower bound in \eqref{eq:1} follows.

For the upper bound, observe that $Q+T\le C_B T^3\sqrt m$ with a constant depending only
on $B$. If $\ell\ge C_B T^3$, take the largest suffix $m\le(\ell/(C_BT^3))^2$.
Write $y=(\ell/(C_BT^3))^2$, taking $C_B\ge1$. Since consecutive suffix sizes
differ by a factor of at most $B$, we have $y/B<m\le y$. As $m_*\le(1+\ell)^2$
and $\ell\ge1$, this gives
\[
 1\le\frac{m_*}{m}\le B C_B^2 T^6(1+1/\ell)^2
       \le 4 B C_B^2 T^6 .
\]
By \eqref{eq:9}, $\sqrt m W_t\le\sqrt{m_*/m}\sqrt{m_*} W_{t_*}$. The last
$K$ checks in \eqref{eq:14} are absorbed in a logarithmic factor since $W_t\ge W_0>0$.
For $\ell<C_B T^3$, $m_*$ is polylogarithmic and Section~\ref{sec:4.4} applies
with $W_n\le m_* W_{t_*}$. This proves \eqref{eq:1} since $\sqrt{m_*} W_{t_*}/N=a_{t_*}/\sqrt{m_*}$.

For subpower $1+\ell$, \eqref{eq:9} sandwiches $\sqrt{m_*}W_{t_*}$ between
$W_n/\sqrt{m_*}$ and $W_n$. This gives the first exponent statement. Taking
logarithms more generally gives \eqref{eq:2}. For $\beta>0$, compare the
SC lower bound $cW_n/N$ with the dynamic upper bound. By \eqref{eq:9} their
ratio is at least $c' m_*^{\eta_0}/(1+\log N)^s$, a power improvement. The
construction uses dense causal checks and may be expensive. There is no complexity
bound beyond the statement about width.

\begin{powercor}
At every fixed $0<\epsilon<1$, the word gap satisfies
$|r_N|\le N^{-\rho}$ eventually for some $\rho>0$ if and only if
\[
 \liminf_{N\to\infty}\frac{\log(1+\log L_N)}{\log N}>0.
\]
The equivalence also holds with $r_N$ in place of $|r_N|$.
\end{powercor}
\begin{proof}
If the lower limit is zero, take a subsequence with $1+\ell=N^{o(1)}$.
Both gaps are positive there and the first exponent statement gives
$r_N=N^{o(1)}$, excluding either saving.

Otherwise fix $0<\beta<1/2$ strictly below the lower limit. We can use
$\ell'=N^\beta$ as a real budget for choosing positions in Section~\ref{sec:5},
then choose the forms for the actual integer width. The pruning bound in
\eqref{eq:13} still holds at the actual $\ell\ge\ell'$ and the final
selection bound is unchanged. Thus $r_N\le \mathsf C(1+\log N)^s
N^{-2\beta\eta_0}$, without any monotonicity assumption on SCL.
For the other sign, the whole-block word bound \eqref{eq:3} gives
$N\Delta_{\rm dyn}^{\rm word}\ge -O_\epsilon(\sqrt N)$ at \emph{every}
width. Indeed take fixed $x$ with $2^{-x}<(1-\epsilon)/2$ and use
Chebyshev with variance $NV$. Since $N\SC\ge cW_n\ge cW_0N^{1/2+\eta_0}$,
we have $r_N\ge-\mathsf C N^{-\eta_0}$. Any $0<\rho<2\beta\eta_0$
works for both signs.
\end{proof}

\section{Exact erasure probabilities with optimized ties}\label{sec:7}

The two rounds in the introduction can have the same peak ambiguity as a
single round. On an erasure channel the lifetime of each unknown bit tells
us exactly how many guesses the decoder must make. Fix any invertible
binary transform, any fixed causal linear forms, a frozen
set, and an erasure pattern $E$. Allow ties to use the pattern and the known
forms but only offsets already revealed. The law below optimizes over these
tie rules. The fair-offset convention is as above. Equivariant randomized
implementations also give the same success for any prescribed offsets. A
uniform random subset at each tie need not be optimal. The optimization
is separate for word and list success.

\paragraph{Lifetimes of unknown bits.} Given the unerased observations,
the compatible words in the fair experiment form an affine space of dimension
$|E|$. In bit order, each bit is either determined by the previous bits and
observations or introduces a new independent fair coordinate. The latter
bit values give a triangular coordinate system. Each frozen offset, revealed
at its position, is now an affine function of the coordinates born so far.

We can rename a coordinate without changing the cut at which it was born.
As each equation arrives we remove the previous pivots in decreasing pivot
index by triangular elimination. If a nonzero linear part remains, its
\emph{latest} coordinate becomes the pivot and the reduced linear form
replaces that coordinate. This is a unit lower triangular change, since the form involves
only itself and earlier coordinates. Equivalently precompute all pivot rows
in the original birth basis, leaving nonpivots as unit rows. An arriving
nonredundant offset reveals exactly the corresponding new coordinate, given
earlier reveals and outputs. The new coordinates are still independent fair
bits. All changes of basis depend on the pattern and forms and require no
future values.

A coordinate born at decision $b$ and revealed at $e$ occupies the discrete
interval $[b,e)$ of cuts \emph{after} decisions. If it is never revealed
put $e=N+1$. A birth at a frozen position is revealed immediately, because
the coefficient of that new variable is one. Such intervals are empty.
At any cut each positive-mass compatible prefix is exactly an assignment
of the currently active coordinates, given the reveals. All such prefixes
have equal score. Extending a prefix either branches on the new coordinate,
filters on a revealed coordinate, or changes nothing in this representation.

\begin{theorem}[Erasure decoding with optimized ties]\label{th:2}
Let $\mathcal I$ be the nonempty intervals and $L=2^b$ with integer $b\ge0$.
At cuts $1,\ldots,N$ set $c_t=b$, except set $c_N=0$ for word output. Let
$r(E)$ be the fewest intervals one must delete so that at every cut the remaining
overlap is at most $c_t$. Then the optimal conditional success and the unconditional
block error on $\mathrm{BEC}(z)$ are
\begin{equation}\label{eq:16}
 s(E)=2^{-r(E)},\qquad
 P_e=1-\sum_{E\subseteq[N]}z^{|E|}(1-z)^{N-|E|}\,2^{-r(E)}.
\end{equation}
For arbitrary integer $L$ the finite recursion below replaces $2^{-r(E)}$.
\end{theorem}

\begin{proof}
Each deletion can be realized by one independent fair guess at birth.
We give priority to prefixes following these guesses. There are at most $2^{c_t}$
such prefixes after each cut. They can be kept, filling unused slots with
other paths. If all guesses are true, the true word is retained and wins
in the word convention. This gives at least $2^{-r(E)}$.

For the converse the interval packing duality is
\begin{equation}\label{eq:17}
 r(E)=\max_{T\subseteq[N]}
 \left(\#\{I\in\mathcal I:I\cap T\ne\varnothing\}-\sum_{t\in T}c_t\right).
\end{equation}
The packing problem maximizes the number kept subject to the cut inequalities
and bounds between zero and one. The incidence matrix has consecutive ones in each column. For
any square submatrix subtract each preceding row from the next, working bottom
up. Each column has at most one $+1$ and one $-1$, so expansion along a sparse
column or zero column sum gives determinant $0,\pm1$ by induction. Unit bounds
and transposition preserve this property.

The covering problem minimizes $\sum c_t y_t+\sum_I z_I$ over nonnegative
integers with $\sum_{t\in I}y_t+z_I\ge1$. Here is a direct justification
of equality with the packing maximum. For the real packing polytope take
a maximizing point with a full independent set of tight constraints, obtained
by moving along a null direction of the tight rows until another one is tight
whenever their rank is deficient. Both signs are feasible locally, so each
such direction preserves optimality. The point is integral by the determinant
property.

Its objective vector of ones belongs to the cone of the tight outward normals.
Indeed every nonnegative combination can be reduced to one on independent
generators by subtracting a dependence until one coefficient vanishes. The
cone is thus a finite union of closed cones on independent generators and
is closed. If the objective lay outside, subtract its nearest cone point.
The difference has nonpositive inner product with every generator and positive
inner product with the objective, by considering segments in the cone and
scaling the nearest point. A small step along it would improve the objective.

Represent the objective on independent tight generators. The coefficients
are integral by the same determinant property on an invertible minor. The
coefficients of cut constraints and upper bounds give $y_t,z_I$ satisfying
the covering inequalities, with equality of objectives by tightness (lower
bounds have right side zero). Every feasible cover bounds every packing by
summing the constraints. Truncate the covering variables at one and subtract
from $|\mathcal I|$ to obtain \eqref{eq:17}.

Fix the observations, tie randomness and all coordinates whose intervals
miss $T$, including any immediate reveals. Group the remaining coordinates
by their first hit in $T$. At that hit none of the current or later groups
has been revealed, and the list depends only on the observations, fixed data
and prior groups. Among the current group's assignments at most $2^{c_t}$
can project from this list, with a singleton winner at the terminal word
cut. The hit groups are independent and fair under the initial conditioning,
not necessarily after survival. Counting successful assignments in order
therefore bounds conditional success by $2^{\sum_{t\in T}c_t-\#\text{hit intervals}}$.
Equation \eqref{eq:17} proves equality. Randomly translating the entire decoding
experiment by a fair vector before running an optimal rule and undoing the
translation makes it equivariant without accessing future offsets. This proves
the fixed-offset version.
\end{proof}

\paragraph{Arbitrary widths.} A birth gives the decoder a choice; a reveal
partitions the assignments it already holds. The value of a state $S$ counts
successful assignments, with the state initially containing only the empty
assignment. At a birth the decoder replaces $S$ by a subset of
$S\times\{0,1\}$ of size at most $L$ that maximizes the continuation value.
At a reveal the two possible values restrict $S$ to disjoint subsets.
After projecting out the revealed coordinate we \emph{sum} their continuation
values. Redundant equations and deterministic extensions preserve the state.
The terminal values are $|S|$ for list output and $\ind_{\{S\ne\varnothing\}}$
for word output. Immediate reveals contribute the same factor to the count
and its normalization and may be omitted. By backward induction the initial
value divided by $2^{|\mathcal I|}$ is the optimal success probability.
Extra paths cannot reduce the optimized value, so
filling to width is permitted. This recursion can be exponential. It uses
no conditional independence assumption after pruning.

\paragraph{Error guarantees across tie rules.}
Let $d_t$ be the number of active coordinates and $d_*=\max_t d_t$.
For static freezing these dimensions can be obtained without elimination
in birth order. If $M$ is the full transform, $[t]=\{1,\ldots,t\}$
and $\mathcal F$ the frozen set, then
\[
 d_t=\operatorname{rank} M_{[t],E}
      -\operatorname{rank} M_{\mathcal F\cap[t],E},
\]
since the second map is a projection of the first and the revealed
values select a fiber. For dynamic checks replace the frozen rows in
the second matrix by the corresponding offset forms in physical coordinates.

For the same code and either output criterion let $e_{\rm best}(L)$
be the error with optimized causal ties. For any full-width SCL tie
rule at $L'\ge L$, its error $e(L')$ satisfies
\[
 (1-\alpha)e(L')\le e_{\rm best}(L),\qquad
 e(L')\le e_{\rm best}(L)+\alpha,\qquad
 \alpha=L\,2^{-\lfloor\log L'\rfloor-1}.
\]
Indeed when $2^{d_*}\le L'$ every positive-mass path survives at
width $L'$, so the success is one for list output and $2^{-d_N}$
for word output. Neither can be exceeded by any rule. Otherwise
even optimal success at $L$ is at most $L2^{-d_*}\le\alpha$ by
counting equal-mass prefixes at a peak cut. Both comparisons hold
pattern by pattern. In particular, for $L'=L=2^b$ with integer $b\ge0$
any full-width rule has at most twice the optimal error. For word output
at this dyadic width the probability of overflow or terminal ambiguity
in~\cite[Sec.~4.2]{thesis} is itself between the actual error and twice
that error, since on this event at most half the assignments can succeed.
For $L=2^b$ and $L'=2^j L$ with integers $b,j\ge0$ the additive error
allowance drops to $2^{-j-1}$. These comparisons permit slack in the
error target.

\paragraph{Reusing the list.}
The example in the introduction comes from a four-bit block with
\[
 (U_1,U_2,U_3,U_4)=(X_1+X_3,X_2+X_4,X_3,X_4).
\]
Erase $X_3,X_4$ and freeze $U_3,U_4$ statically. The active
intervals are $[1,3)$ and $[2,4)$. At the second decision all four
assignments are equally likely. The final two checks identify one of
them. Conditional on these erasures, optimal success at width two is $1/2$. For a direct
sum of two such blocks in sequence, the same width gives success
$1/4$ by~\eqref{eq:16}. The four intervals have maximum overlap two,
just as in a single block.

The same peak ambiguity can conceal a dependence on the tie rule.
For the two-level binary transform, erase $X_2,X_3$ and freeze
$U_3,U_4$ statically. With width two, the decoder again keeps two of
four equally likely assignments. This time $U_3$ reveals $X_3$
up to a known shift and $U_4$ gives no further information.
Keeping one assignment for each value of $X_3$ gives word success
$1/2$. A uniformly chosen pair has equal $X_3$ with probability $1/3$,
in which case its word success is $1/4$. Averaging gives $5/12$.

\section{Word decoding at and above the square-root scale}\label{sec:8}

For word output the final choice still costs a full-block test, however
wide the list. Once the width can absorb the fluctuations on shorter
intervals, this test alone determines the limiting constant. Recall that
$V$ is the variance of the one-use
posterior surprisal, positive by \eqref{eq:6}, and that $\Phi$ is the standard
normal distribution function.

\begin{theorem}[Word output at large widths]\label{th:3}
If $\ell/\sqrt N\to\infty$, then at any fixed $0<\epsilon<1$,
\begin{equation}\label{eq:18}
 \sqrt N\,\Delta_{\mathrm{dyn}}\longrightarrow \sqrt V\,\Phi^{-1}(1-\epsilon).
\end{equation}
If $\liminf\ell/\sqrt N>0$ and $0<\epsilon<1/2$, then $\Delta_{\mathrm{dyn}}=\Theta(N^{-1/2})$.
These claims use bounded orders only. At this boundary a list of final words
and a single final answer have different converses.
\end{theorem}

\begin{proof}
We need a bound on fluctuations that improves as the interval shortens.
Write $H_j=\E S_{[1,j]}$, allowing $j=0$ with value zero, and let
\[
 R=\max_I|S_I-\E S_I|,\qquad R_p=\max_{|I|\le N/p}|S_I-\E S_I|
\]
for a cut of size $p$. We claim that
\begin{equation}\label{eq:19}
 \E R\le C_B\sqrt N,\qquad
 \E R_p\le C_B\sqrt N\,p^{-1/4}.
\end{equation}
Indeed at depth $j$ each node sum has fourth centered moment at most $\mathsf C(N/P_j)^2$
by \eqref{eq:4}, the binary exponential tail and the fourth-moment expansion
for independent centered variables. The expected maximum absolute deviation
at that depth is at most the fourth root of the sum of moments, at most $\mathsf C'\sqrt N P_j^{-1/4}$.
An interval uses at most $2B$ complete nodes per level in its maximal decomposition.
Short intervals cannot contain larger nodes than their own length. Summing
the geometric bounds proves both estimates.

Full-word success satisfies $\Pr(G)\le\Pr(S_{[1,N]}\le f+T)+2^{-T}$ by \eqref{eq:3}
with $f=N-k$. The total surprisal is the sum of $N$ independent physical
surprisals by invertibility. The classical central limit theorem with $T=\lceil 5\log N\rceil$
therefore gives the lower bound in \eqref{eq:18}, also for static codes,
at any width.

If $\ell/\sqrt N\to\infty$, choose integers $b_N$ with $b_N/\sqrt N\to\infty$
and $b_N=o(\min(N,\ell))$. For a fixed real $z>\sqrt V\,\Phi^{-1}(1-\epsilon)$
take $f=\lceil H_N+z\sqrt N\rceil$ and assign cumulative frozen counts
\[
 F(j)=\max\{0,\lfloor H_j\rfloor-b_N,\ f-(N-j)\}.
\]
For large $N$ this runs from zero to $f$ in increments zero or one. On $R\le b_N$,
which has probability tending to one, $S_{[1,j]}-F(j)\le2b_N+1$ everywhere.
Just before an information bit the last term cannot attain the maximum since
it increases at the next step. Thus the prefix discrepancy there is nonnegative,
either by nonnegativity of surprisal or by $R\le b_N$. Every interval starting
at an information bit has discrepancy at most $2b_N+1$, and every such terminal
interval has discrepancy at most $S_{[1,N]}-f$. Apply \eqref{eq:13} and the
central limit theorem, then decrease $z$ to the stated quantile.

Finally suppose $\ell\ge c\sqrt N$ for fixed $c>0$. With probability at least
$1-\epsilon/2$ we have both $R\le D\sqrt N$ and $R_p\le c\sqrt N/8$ for fixed
sufficiently large $D$ and a sufficiently large bounded cut $p$ (choose the
first cut exceeding a fixed threshold). This follows by Markov and the two
expectation estimates. We apply the rounding rule of Section~\ref{sec:5.2} with
cumulative charge $H_j+Dp j/\sqrt N$. On the indicated event, every interval
longer than $N/p$ has surprisal at most its charge, and shorter ones exceed
their charge by at most $c\sqrt N/8$. In the rounding argument the completely
frozen tail is controlled by its length plus $T$ except on an event of probability
at most $N^2 2^{-T}$. Hence $Q=c\sqrt N/8+1+T$ suffices. Converting the last
$\lceil Q+T\rceil$ information positions to checks and applying \eqref{eq:13}
costs $O(\sqrt N)$ in total deficit. For $\epsilon<1/2$ the normal converse
is strictly positive.
\end{proof}

\section{Exact evaluation for noisy observations}\label{sec:9}

In the erasure example, retaining the right pair mattered because a later
check could distinguish its members. With noise, a wider list can improve
survival without improving the final choice at all. A four-bit example
shows this distinction. We compute both probabilities by a finite recursion
which uses the actual likelihoods and can take exponential time.

Condition on $Y=y$ and form the unconstrained posterior mass $p(v)$ for every
prefix $v$, including $p(\varnothing)=1$. The initial list consists of the
root alone. Each state is a list of prefixes of the same length. Its value counts \emph{unnormalized
posterior mass} relative to the root.

\begin{itemize}
\item At an information step both extensions of each prefix are available.
Uniform ties give the average continuation value over legal top-$L$ sets,
each equally likely. Optimized ties give the maximum instead, separately
for the desired output criterion.
\item At a frozen step each possible offset defines a successor list by
the given form. The two continuation values \emph{add}.
\item At the leaves the value is the sum of surviving masses for list
success or their maximum for word success, with zero on the empty list.
\end{itemize}

The initial value averaged over $Y$ is the exact success probability
for the random-offset experiment. Indeed the offsets are functions of the
true path, so their branches are disjoint events already weighted in the
leaf mass. The decoder can choose a tie continuation based on past reveals
but cannot condition it on the next offset. Induction over the remaining
levels proves the rules. Translation gives fixed offsets for BMS under the
stated symmetry conventions.

For a prescribed offset string on an asymmetric channel, following its one
branch at each frozen step evaluates a \emph{fixed causal rule} under the
fixed-code output law. Reoptimizing a tie using a future prescribed offset
would give the decoder extra information. Pruning still uses
the unconstrained scores, but terminal success uses the \emph{fixed-code conditional
mass} for terminal success (at a terminal tie compatible words of equal score
have equal mass). For a rational finite-output channel these operations can
use exact rational arithmetic. With a general output alphabet the last
expectation is an integral. The recursion gives no effective integration
rule or polynomial bound on bit complexity.

For example use the binary two-level transform, information bits 1 and 3,
and offsets added to the checks $U_2=U_1$ and $U_4=U_1+U_3$. For output
rows $(3/4,1/4)$ and $(1/2,1/2)$, uniform ties and fair offsets give the
following curve. Word success plateaus at width two while list success continues
to rise.

\begin{center}
\begin{tabular}{@{}rcc@{}}
\toprule
Width & Word success & List success\\
\midrule
$1$ & $579/2048$ & $579/2048$\\
$2$ & $1775/4096$ & $563/1024$\\
$3$ & $1775/4096$ & $1599/2048$\\
$\ge 4$ & $1775/4096$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

The bounds \eqref{eq:1}, \eqref{eq:7}, \eqref{eq:13} and the erasure
formula \eqref{eq:16} avoid this search. How much of the difference between
survival and selection persists at the square-root scale?

\section{The critical regime and its Gaussian optimization}\label{sec:10}

Section~\ref{sec:8} leaves the constant open when the list size is about
$2^{c\sqrt N}$. At this width we can account for the final choice by
changing just the last row of a cut. One scalar per row specifies the check
allocation, but testing it requires the \emph{joint} fluctuations of the rows.

In Sections~\ref{sec:10}--\ref{sec:12} fix an infinite sequence of the bounded
levelwise kernels. More generally the finite schedules need only stabilize
on each fixed initial segment. Write $T$ for the centered Gaussian limit
of the total normalized surprisal, of variance $V$ as in Section~\ref{sec:1.2}.
We use $x$ for a slack measured in bits. For a cut $p=P_t$, define
\begin{equation}\label{eq:20}
 Z^{N,p}_i=\frac{S_{\mathrm{row}\ i}-m h_i}{\sqrt N},
 \qquad
 G^p\sim \mathcal{N}(0,\Sigma_p),\qquad
 (\Sigma_p)_{ij}=p^{-1}\Cov(X_{i1},X_{j1}).
\end{equation}
The $X$'s are the single-column variables in \eqref{eq:4}. Sums of adjacent
children give the parent, in distribution jointly at every coarser cut, both
for $Z$ and for $G$. This follows by grouping the same physical experiment
and taking covariances. In particular $T=\sum G^p_i$ at every cut. Write
$v_{st}=\sum_{s<i\le t}v_i$ for a vector $v$ and $0\le s<t\le p$, with the
cut depth suppressed when using $s,t$ as boundary indices.

Define the event and two finite optimization problems
\begin{equation}\label{eq:21}
\begin{aligned}
 \mathcal{E}_p(v,d;c)&=\{v_{st}-d_{st}\le c\,\ind_{\{t<p\}}\quad(0\le s<t\le p)\},\\
 F_{N,p}(c,z)&=\sup_{\sum d_i=z}\Pr(\mathcal{E}_p(Z^{N,p},d;c)),\\
 F_p(c,z)&=\sup_{\sum d_i=z}\Pr(\mathcal{E}_p(G^p,d;c)),\qquad
 F(c,z)=\inf_{p=P_t}F_p(c,z).
\end{aligned}
\end{equation}
All allocations are deterministic real vectors, with negative entries allowed.
For a terminal list, replace the right side in every interval inequality by $c$. Its
two optima are exactly the word optima at $(c,z+c)$, by adding $c$ to the
last allocation. The same change works before taking any limit. Cut refinement
can only decrease the two optima by grouping allocations and retaining only old intervals.

\begin{theorem}[The transition curve]\label{th:4}
Suppose that the schedules stabilize on every fixed initial segment.
For $c>0$ the function $F$ is continuous, positive, jointly log-concave and
strictly increasing from zero to one in $z$. Put $u=1-\epsilon$ and define
$D(c)$ by $F(c,D(c))=u$. Whenever $\ell/\sqrt N\to c\in(0,\infty)$,
\begin{equation}\label{eq:22}
 \sqrt N\,\Delta_{\mathrm{dyn}}^{\mathrm{word}}\longrightarrow D(c),
 \qquad
 \sqrt N\,\Delta_{\mathrm{dyn}}^{\mathrm{list}}\longrightarrow D(c)-c.
\end{equation}
For static codes these numbers are lower bounds on the corresponding lower limits.
In particular the list gap can be negative. The function $D$ is convex and
strictly decreasing, and
\[
 D(c)>z_0:=\sqrt V\,\Phi^{-1}(u)\quad(0<c<\infty),
 \qquad \lim_{c\to\infty}D(c)=z_0 .
\]
\end{theorem}
Section~\ref{sec:12} proves the strict inequality and quantifies the limit.
Section~\ref{sec:13.4} gives the order of divergence at zero.

\subsection{Finite comparison and extension of allocations}\label{sec:10.1}

The converse reads a real allocation directly from a code. The reverse
direction must also control intervals ending inside a row. For a code of
normalized deficit $z=(NC-k)/\sqrt N$ let $d_i=(f_i-mh_i)/\sqrt N$.
By \eqref{eq:3} simultaneously on the cut intervals, for any $x>0$ its word
success is at most
\begin{equation}\label{eq:23}
 F_{N,p}((\ell+x)/\sqrt N,z+x/\sqrt N)+p(p+1)2^{-x}/2.
\end{equation}
Indeed the additional $x$ for terminal intervals is absorbed by the last
allocation. For list success use $F_{N,p}((\ell+x)/\sqrt N,z+(\ell+x)/\sqrt N)$
instead. These bounds even allow a stronger decoder subject to the causal
width restrictions of Section~\ref{sec:1}.

Conversely let $d$ satisfy $0\le mh_i+\sqrt N d_i\le m$ in each row. Let $r\ge0$ and suppose
\[
 \ell\ge c\sqrt N+4r+1+x,\qquad K=\lceil4r+1+x\rceil.
\]
There is a dynamic code of normalized deficit at most $\sum d_i+K/\sqrt N$ and word success at least
\begin{equation}\label{eq:24}
 \Pr(\mathcal{E}_p(Z^{N,p},d;c))-\Pr(R_p>r)-(N^2+N)2^{-x}.
\end{equation}
For list output use the event with all right sides $c$ and set the deficit
surcharge to zero. Here $c\ge0$, $x>0$ and $R_p$ is the maximum absolute centered interval sum
on lengths at most $m$, as in~\eqref{eq:19}.

To see this, start with the leaf entropies as real charges. In row $i$ distribute
a positive $\sqrt N d_i$ proportionally to leaf capacities and a negative
one proportionally to leaf entropies. Ignore a zero adjustment. Conservation
and feasibility keep all charges in $[0,1]$. Round by taking the floor of
the cumulative sum, freezing at increments. Within a row the cumulative adjustment
moves monotonically from one endpoint to the other. Denote its fraction traversed
by $\theta$, using linear interpolation for zero adjustment. The centered
prefix noise differs from the interpolation with that same $\theta$ by at
most $2R_p$, since the partial and whole row noises both have absolute value
at most $R_p$.

For any two ordered endpoints use the same uniform random number to round
each interpolant to its right boundary with probability $\theta$, otherwise
to its left boundary. They stay ordered even within a row. Thus an interpolated
discrepancy difference is an average of coarse interval discrepancies, including
zero for equal boundaries. A terminal right endpoint stays terminal. On the
event in \eqref{eq:24} with $R_p\le r$, the discrepancy on any interval is
therefore at most $c\sqrt N+4r+1$, and on any terminal interval at most $4r+1$
for word output. The two floor errors lie in the same unit interval, so
their difference costs less than one.

Convert the last $K$ information bits to checks as in Section~\ref{sec:5.2},
or all if fewer. Every remaining information start sees the full decrease
on its terminal interval. Apply \eqref{eq:13}. This proves \eqref{eq:24},
with the conversion omitted for list output.

At a fixed cut, every bounded allocation becomes feasible as $N$ grows. In fact $0<h_i<1$
at any finite cut. If the physical posterior has positive probability of
being strictly between zero and one and unequal to $1/2$, on the event of
all such observations every input string has positive probability and every
nonempty parity is biased. Otherwise the channel posterior is either deterministic
or fair, and both the all-known and all-unknown events have positive probability.
These arguments also show that \emph{every nonempty interval} of single-column
surprisals has positive variance. In the first case a constant conditional
surprisal would force a uniform conditional distribution on every interval
string for every preceding string, contradicting the biased first parity
of that interval. In the second case compare the two extreme events.

\subsection{A uniform estimate for refinements}\label{sec:10.2}

The cost of passing from a coarse allocation to a finer one comes from
the two partial rows at the ends of an interval. For $q=P_j\le p$ let $R^G_{q,p}$ denote the largest absolute Gaussian interval
sum at cut $p$ spanning at most $1/q$ of the full length. The following estimates
have constants depending only on $B$.
\begin{equation}\label{eq:25}
 \E R^G_{q,p}\le C_B q^{-1/4},\qquad
 \E R_q/\sqrt N\le C_B q^{-1/4}.
\end{equation}
At any depth with $a$ nodes a Gaussian node has variance at most $9/a$ by
\eqref{eq:4}, \eqref{eq:6}, \eqref{eq:20}, hence fourth moment at most $243/a^2$.
For an empirical node the centered fourth moment divided by $N^2$ is bounded
by $\mathsf C/a^2$ by expanding the independent sum, as in~\eqref{eq:19}.
Sum the expected maxima over depths beginning at $q$, using at most $2B$
nodes per depth and the fourth root of the sum of fourth moments. The Gaussian
bound also holds after projecting all the row variables onto a
common subspace of their Gaussian linear span or onto its orthogonal
complement in that span. These projections preserve joint Gaussianity
and can only decrease variances. We use this convention throughout.

An explicit approximation guarantee, valid for every $r>0$, is
\begin{equation}\label{eq:26}
 F_q(c,z)\ge F(c,z),\qquad
 F(c+4r,z+4r)\ge F_q(c,z)- C_B q^{-1/4}/r.
\end{equation}
Indeed split each coarse allocation equally among its descendants at any
finer cut. Apply the interpolation argument with $R^G_{q,p}$ and add $4r$
to the last allocation. The infimum over refinements gives the claim
without any need to construct a continuum Gaussian process.

\section{Inverting the cut probabilities}\label{sec:11}

At a fixed cut every nonempty interval has a continuous Gaussian marginal,
even when the joint covariance is singular. This suffices to approximate
the success probability uniformly over allocations. To invert that
probability after refinement we must also show that its limit has no
flat portion.

\subsection{Fixed-cut Gaussian approximation}\label{sec:11.1}

For each fixed cut $p$, the sum over the $m$ columns in~\eqref{eq:20}
converges in distribution to $G^p$. We need the error to be independent of
the thresholds, since the optimizing allocation may vary with length. Write
the standardized column vector as $(X_{i1}-h_i)_{i=1}^p/\sqrt p$. Replace
independent copies, one at a time in the sum divided by $\sqrt m$, by Gaussian
vectors with the same covariance. Taylor expansion of a smooth test function
with bounded third derivatives through order two cancels its first two terms
after the constant, leaving a total error bounded by $C_p m^{-1/2}$ times
the third derivative bound. The finite third moments follow from \eqref{eq:6},
and Gaussian moments are finite by integration.

Approximate each threshold indicator by a smooth cutoff changing over a strip
of width $\delta$, multiplying the cutoffs for all inequalities. For instance
integrate the normalized density proportional to $t^4(1-t)^4$ on $[0,1]$
and use constant extensions. The third derivative bound is $O_p(\delta^{-3})$.
Each Gaussian strip has probability $O_p(\delta)$ uniformly in its location
by the positive interval variances. Upper and lower approximations and then
$\delta\downarrow0$ give convergence \emph{uniform in the thresholds}.

The same density bound gives continuity uniformly under small translations
of the thresholds. Hence $F_{N,p}(c_N,z_N)\to F_p(c,z)$ for $(c_N,z_N)\to(c,z)$,
translating $d_p$ to change the total. The scalar case of this replacement argument
also supplies the central limit step of Section~\ref{sec:8}.

\subsection{Monotonicity of the regression on the total}\label{sec:11.2}

A fluctuation in the total can help the decoder on every interval at
once, provided each interval moves in the same direction as the total.
For every cut interval $I$, write
\[
 b_I=\Cov(G^p_I,T)/V,\qquad B_I=G^p_I-b_I T .
\]
Then $0\le b_I\le1$, the $b_I$ add over disjoint consecutive intervals, and
the entire residual vector is independent of $T$. The last fact follows by
representing the Gaussian as linear forms in independent standard normals
and rotating the axis of $T$ to the first coordinate. Additivity and $b_{[1,p]}=1$
reduce the sign claim to nonnegative covariance in one column.

Condition on the physical outputs. Each input bit can be translated to an
independent bit of parameter $a_j\in[0,1/2]$ by subtracting a most likely
value. The resulting translations of the ordered bits do not change the surprisals.
Let $H_I(a)$ be the conditional entropy of the interval given its past for
this product law. It increases weakly in each $a_j$. Indeed increasing that
parameter is achieved by adding an independent flip at coordinate $j$. Conditioning
also on the flip restores the original entropy because both strings undergo
known translations. Removing the flip from the conditioning can only increase
entropy.

Given the outputs, the covariance of the realized interval surprisal with the total surprisal equals
\begin{equation}\label{eq:27}
 \sum_{j:0<a_j<1/2} \log((1-a_j)/a_j)\ a_j(1-a_j)\,
                         \partial_{a_j} H_I(a)\ \ge 0.
\end{equation}
For the identity differentiate the expectation of the negative conditional
log probability. The term from differentiating that logarithm sums to zero
by normalization at each past. The product-law score in natural units is
$(X^{\mathrm{flip}}_j-a_j)/(a_j(1-a_j))$, where $X^{\mathrm{flip}}_j$ denotes
the translated input. The physical surprisal is affine in that bit with the
displayed log slope. Boundary coordinates contribute constant physical surprisal
and can be omitted, with the other derivatives taken on the fixed support.

Finally the two conditional means $H_I(a)$ and $\sum h_2(a_j)$ are increasing
in independent parameters. Their covariance is nonnegative by conditioning
one parameter at a time, using $2\Cov(f(A),g(A))=\E[(f(A)-f(A'))(g(A)-g(A'))]$
with an independent copy, and induction for the remaining conditional means.
Total covariance proves the assertion.

In fact $b_I>0$ for every nonempty interval. In the known-or-fair
case the conditional mean is an increasing, nonconstant function of
independent erasure indicators. Its covariance with their sum is
positive, since changing some coordinate changes the conditional mean
on a set of positive probability.
Otherwise restrict to the positive-probability event that all
$a_j\in(0,1/2)$. On this event $H_I$ is concave in each $a_j$
separately, by concavity of conditional entropy in the joint law
(or by conditioning on a mixture label). If all derivatives were zero,
replacing any one bit by a fair bit would leave $H_I$ unchanged.
Indeed, a zero derivative and monotonicity force a concave section to
be constant up to $1/2$. Equality on forgetting the added fair flip
means that the translated interval and the flip are conditionally
independent given the translated past. Both flip values are possible
at every such past. Comparing their two conditional laws gives invariance
under the simultaneous translation of past and interval induced by
each physical bit flip. All strings have positive mass and these
translations span the past and interval space by invertibility.
In particular the conditional law would be uniform for every past,
contradicting the biased first parity. Thus \eqref{eq:27} is strictly
positive on this event.

\subsection{Positivity, regularity and range}\label{sec:11.3}

The residual prefixes $B_{0s}$ have a uniformly positive probability of all
being within any prescribed $r>0$ of zero. To prove this for arbitrarily
fine $p$, project the Gaussian variables onto the span of the $q$ coarse
rows and its orthogonal complement, with $q$ fixed and large. The complementary
prefixes vanish at coarse boundaries, so by \eqref{eq:25} their maximum absolute
value exceeds $r/2$ with probability at most $2C_B q^{-1/4}/r<1/2$. The projections
of the residual prefixes have norms bounded by $C_B$ by \eqref{eq:25} at
$q=1$ and the Gaussian absolute first moment. They are simultaneously within
$r/2$ whenever the Euclidean length of at most $q$ independent standard normals
is below $r/(2C_B)$. The two events are independent, with a lower bound independent
of $p$. Refinement covers smaller cuts.

Allocate $d_i=b_{\{i\}}z$ and transfer $c/2$ from the first row to the last
(cancel the transfer for $p=1$). On $T\le z$ and $\max_s|B_{0s}|<c/4$ all
constraints hold. Nonterminal intervals lose at most $c/2$ from the transfer,
proper suffixes gain $c/2$, and the total requires only $T\le z$. Independence
and the preceding paragraph give $0<F(c,z)\le\Phi(z/\sqrt V)<1$.

For log concavity we use a one-dimensional transport argument, integrating
out one independent normal at a time.
In independent standard normal coordinates multiply their density by $\exp(-k\sum_j (L_j)_+)$,
where $L_j\le0$ are the affine inequalities in \eqref{eq:21}, including the
parameters as variables. The result is jointly log-concave. Integrating out
one coordinate preserves this property.

Indeed for two positive continuous integrable sections $f,g$ normalize their
masses to one and divide the intermediate section $h$ by the corresponding
geometric mean of the masses. For $0<\lambda<1$, $h((1-\lambda)x+\lambda y)\ge f(x)^{1-\lambda}g(y)^\lambda$.
Match the two cumulative distributions by $y=y(x)$, with $y'=f(x)/g(y)$.
The change of variable $(1-\lambda)x+\lambda y(x)$ has derivative at least
$(y')^\lambda$ by the arithmetic-geometric mean inequality. Thus $\int h\ge\int f=1$.
Gaussian domination gives continuity of the integrated sections. Repeat and
take $k\to\infty$ by bounded convergence under the normal law.

Convex combinations of nearly optimal allocations now prove log concavity
of $F_p$. The decreasing limit preserves it. Finite concavity of $\ln F$
implies continuity in the open domain. Indeed on a small box its corner values
bound it below, zero bounds it above, and line slopes on a concentric half
box are bounded by the oscillation divided by the margin.

Increasing $z$ by adding to the last allocation preserves feasibility. To
see the limit one as $z\to\infty$, choose $q$ large and $M$ large so that
$R^G_{q,p}\le c/4$ and $R^G_{1,p}\le M$ simultaneously with arbitrarily high
probability uniformly for $p\ge q$, by \eqref{eq:25}. Allocate $Mq/p$ to
each row and add $c/4$ to the last. Long intervals receive at least $M$,
and short suffixes receive at least $c/4$. Thus the limit is one. The limit
zero at the other end follows from the total constraint. A nondecreasing
concave logarithm with limit zero, everywhere strictly negative, cannot have
a constant segment. This proves strict increase in $z$. The superlevel set
$F\ge u$ is convex, so $D$ is convex, nonincreasing and continuous for $c>0$.

\subsection{Operational passage}\label{sec:11.4}

The converse can test any fixed cut, whereas the construction needs only
one sufficiently fine cut. Let $x=\lceil5\log N\rceil$. If a sequence of word codes had normalized
deficits bounded above by some $z<D(c)$ on a subsequence, \eqref{eq:23} and
Section~\ref{sec:11.1} would imply $u\le F_p(c,z)$ for every fixed cut. This
contradicts \eqref{eq:21}.

For achievability fix $z>D(c)$. Continuity gives $c'<c$ and $z'<z$ with
$F(c',z')>u$. We reserve slack $\rho>0$ with $4\rho<\min(c-c',z-z')$ for
the two partial rows. We can now fix a cut $p$ so large that $C_Bp^{-1/4}/\rho$
is less than one third of the success margin, then fix an allocation
within one third of that margin of the optimum at $(c',z')$. The remaining third covers
the fixed-cut approximation and the counting error together.
Equations \eqref{eq:24}, \eqref{eq:25}
with $r=\rho\sqrt N$ and fixed-cut convergence give success at least $u$
and deficit at most $z\sqrt N$ in bits for all sufficiently large lengths.
For list output the same argument uses the continuous function $F(c,z+c)$:
at the chosen cut start from a word allocation of total $z'+c'$ and
subtract $c'$ from its last coordinate. This proves \eqref{eq:22}.
In particular the order of choices does not require a high-dimensional central
limit approximation at a growing cut.

\section{The penalty at finite normalized width}\label{sec:12}

Even when the total surprisal permits success, a prefix can exhaust the
list before a later check resolves the ambiguity. Conditioning on the
total isolates the fluctuation responsible for this loss. At a cut write
$B_s=B_{0s}$, $B_0=B_p=0$, and define
\begin{equation}\label{eq:28}
 \sigma_p^2=\max_{0<s<p}\left\{\Var G^p_{0s}
             -\Cov(G^p_{0s},T)^2/V\right\},\qquad
 \sigma^2=\sup_p\sigma_p^2,
\end{equation}
with empty maximum zero. These numbers are nondecreasing under refinement
and bounded by \eqref{eq:25}. They describe the prefix fluctuation left after
the total surprisal is known.

\begin{theorem}[Decay of the word penalty]\label{th:5}
Under the hypotheses of Theorem~\ref{th:4}, $0<\sigma^2<\infty$.
Let $M_p=\max_{0\le s\le p}|B_s|$ and $t_c$ be the first depth with
$P_{t_c}\ge c^2$. For all sufficiently large $c$,
\begin{equation}\label{eq:29}
 \begin{aligned}
 D(c)-z_0&\asymp \sup_p \E (M_p-c/2)_+,\\
 C_1 c^{-2} &\le e^{c^2/(8\sigma^2)}(D(c)-z_0)
                  \le C_2 c^{-2} W_{t_c}.
 \end{aligned}
\end{equation}
Constants depend only on the channel, order bound and target. In
particular $\lim_{c\to\infty}c^{-2}\ln(D(c)-z_0)=-1/(8\sigma^2)$.
For the repeated binary \Ar{} kernel on any $\mathrm{BEC}(\gamma)$,
$0<\gamma<1$, a finite cut determines $\sigma^2$ and the set
$\mathcal P$ of regression coefficients $b_{(0,s]}$ of the maximizing
prefixes, by the stopping rule in Section~\ref{sec:12.4}. Then
\[
 D(c)-z_0\sim
 \frac{8\sigma^3}{\sqrt{2\pi}}\!
 \left(\sum_{\beta\in\mathcal P}\frac1{\sqrt{\beta(1-\beta)}}\right)
 \frac{e^{-c^2/(8\sigma^2)}}{c^2}.
\]
For $\gamma=1/2$ this gives $\sigma^2=1/32$ and
$D(c)-z_0\sim e^{-4c^2}/(16\sqrt{\pi}\,c^2)$.
In all these statements the blocklength limit in \eqref{eq:22} is taken first.
\end{theorem}

\subsection{The obstruction at a prefix}\label{sec:12.1}

Some prefix must retain randomness after regression on the total. In the
first kernel clear the already acquired
coordinates until the first parity on $r\ge2$ untouched coordinates, as in
Section~\ref{sec:4.2}. This row occurs before the last. If the posterior
sometimes has a strictly intermediate, nonfair parameter, condition on this
for every input in the kernel. All assignments have positive probability.
As a function of these assignments the prefix surprisal through this parity
is the sum of the acquired single-bit surprisals and a nonconstant two-valued
function of the parity. Holding other bits fixed, its mixed difference on
two of the untouched bits is nonzero. The total surprisal is additive, so
no affine regression on the total can be exact.

In the remaining case the posterior is known or fair. The prefix surprisal
is zero with no erasures, one with just one of the two untouched bits erased,
and one with both erased, keeping every other bit known. The totals are zero,
one and two. All three events have positive probability. This again rules
out an affine relation. For the binary kernel on $\mathrm{BEC}(1/2)$ the
two row surprisals are the OR and AND of independent fair erasure flags
(cf.~\cite{varentropy}). Both have variance $3/16$ and their covariance is
$1/16$. Division by two in~\eqref{eq:20} gives the matrix
$\left(\begin{smallmatrix}3&1\\1&3\end{smallmatrix}\right)/32$,
giving $\sigma_2^2=1/32$. There are only finitely many possible first
kernels, so $\sigma$ is bounded away from zero uniformly in the schedule.

The prefix and its complementary suffix constrain this fluctuation from
opposite sides. Write $U(z)=\Phi(z/\sqrt V)$ and $\overline\Phi=1-\Phi$. For every $h>0$,
\begingroup
\let\amsaligned\aligned
\def\aligned{\amsaligned[c]}
\begin{equation}\label{eq:30}
\begin{aligned}
 [U(z)-U(z-h)]\,2\overline\Phi\left(\frac{c+h}{2\sigma}\right)
 &\le U(z)-F(c,z)\\
 &\le U(z)\sup_p\Pr\left(\max_s|B_s|>c/2\right).
\end{aligned}
\end{equation}
\endgroup
Indeed conditional on $z-h\le T\le z$, the prefix and complementary suffix
constraints at a proper boundary trap $B_s$ in an interval of length $c+z-T\le c+h$.
The centered interval maximizes the mass of a centered normal by symmetry
and decreasing density. The largest boundary variance increases to the
supremum under refinement, giving the lower bound.
For the reverse bound use exactly the transfer of Section~\ref{sec:11.3}.
When $|B_s|\le c/2$ all internal differences are at most $c$, prefixes at
most $c/2$ and proper suffixes at most $c/2$ before the transfer, after subtracting
the regression part. As $b_I\ge0$ and $T\le z$, all constraints hold. The
residual vector is independent of $T$.

Thus $D(c)>z_0$ for finite $c$. By \eqref{eq:25} at $q=1$ the right
side of \eqref{eq:30} tends to zero uniformly in the schedule, so
$D(c)\to z_0$ by testing each $z>z_0$. Convexity and monotonicity
now give strict decrease. This completes Theorem~\ref{th:4}.

\paragraph{A cut with two rows.}
For the binary kernel on $\mathrm{BEC}(1/2)$ the covariance above gives
$V=1/4$ and $b_{\{1\}}=1/2$. Given $T=t\le z$, the constraints on
$B_1$ reduce to
\[
 d_1-z+t/2\le B_1\le d_1+c-t/2 .
\]
Their midpoint is independent of $t$. The choice $d_1=(z-c)/2$
centers the interval for every $t$, and is therefore optimal. With
$\sigma_2^2=1/32$, this gives the explicit expression
\[
 F_2(c,z)=\int_{-\infty}^z
  \sqrt{2/\pi}\,e^{-2t^2}
  \left[2\Phi(2\sqrt{2}\,(c+z-t))-1\right]\,dt .
\]
Inverting this expression at $1-\epsilon$ gives a lower bound on
$D(c)$ because refinement can only decrease the success probability.

\subsection{Reduction to a Gaussian maximum}\label{sec:12.2}

The probability of crossing a boundary does not by itself give the size
of the loss. Integrating over the available slack turns that probability
into a mean excess. Write $\Psi(c)=\sup_p\E(M_p-c/2)_+$. We first prove
the comparison in \eqref{eq:29}, eliminating the optimization over allocations. Throughout
take $z$ in a fixed compact neighborhood of $z_0$ and write $a=z-T$ on
$T\le z$. The density of $a$ there is bounded above, and bounded below
on $[0,1]$, uniformly in $z$.

For any allocation, each proper prefix and its complementary suffix
confine the residual vector to a translate of the box
$[-(c+a)/2,(c+a)/2]^{p-1}$. Its Gaussian probability is largest at
zero translation. Indeed it is even and log-concave in the translation
by the integration argument in Section~\ref{sec:11.3}, including for a
singular Gaussian. Consequently
\[
 U(z)-F(c,z)\ \ge\ C_1\sup_p\int_0^1
                   \Pr\{M_p>(c+a)/2\}\,da .
\]
For each $p$ the integral on $[0,\infty)$ is $2\E(M_p-c/2)_+$. To control what is
lost by truncation we will use a bound on small increments.

\paragraph{Short intervals.}
For any coarse cut $q$ and any refinement $p$, including after a common
orthogonal projection, we have
\[
 \Pr\{R^G_{q,p}>y\}\le C_B q\exp(-k_B q y^2),\qquad q y^2\ge1,
\]
for some $k_B>0$. At depth $j$ below $q$ there are at most $qB^j$
nodes, each of variance at most $9/(q2^j)$. Give each a threshold
$A y 2^{-j/4}$ with $2BA\sum_{j\ge0}2^{-j/4}=1$ and use at most $2B$
nodes per depth. The normal tail bound and a union bound give
$2q\sum_{j\ge0}B^j\exp(-A^2 q y^2 2^{j/2}/18)$, proving the estimate.
For example, \eqref{eq:26} thus also holds with error
$C_B q\exp(-k_B q r^2)$ when $qr^2\ge1$.

For a preliminary tail estimate take the first cut $q$ exceeding
$K y^4$ with $k_B K>1/(2\sigma^2)$ uniformly in the schedule. A threshold of $y-1/y$ at the
coarse boundaries leaves $1/y$ for short residual increments. This gives
\[
 \sup_p\Pr(M_p>y)\le \mathsf C y^4 e^{-y^2/(2\sigma^2)}
 \qquad(y\ \text{large}).
\]
We may always refine $p$ first. The omitted integral over $a>1$ is
therefore $o(c^{-2}e^{-c^2/(8\sigma^2)})$. On the other hand, by
taking a single coordinate and passing to the supremum of its variance,
\[
 \Psi(c)\ge \E(|\sigma Z|-c/2)_+\asymp
                  c^{-2}e^{-c^2/(8\sigma^2)},\qquad Z\sim\mathcal N(0,1).
\]
The last estimate follows by integrating the normal density above $c/2$
with the substitution $y=c/2+v/c$.

For the opposite inequality take the transfer allocation of
Section~\ref{sec:11.3}. Before varying $c$, fix a cut $q$ large enough
that $k_B q/4>1/(8\sigma^2)$ uniformly, using the lower bound on $\sigma$.
Intervals of relative length at most $1/q$ can violate a constraint
only if their absolute residual exceeds $c/2$. The short-interval
bound makes their total probability $o(\Psi(c))$, uniformly in
$a\ge0$. Every longer interval contains a complete row at the next
cut after $q$. Hence $b_I\ge 2\delta$ for some fixed $\delta>0$ by
Section~\ref{sec:11.2} and finiteness of the possible initial segments.
For such intervals $M_p\le c/2+\delta a$ suffices. Proper prefixes and
suffixes need only one residual, and internal intervals use a difference
of two. Integrating in $a$ for each fixed cut and only then taking the
supremum gives
\[
 U(z)-F(c,z)\le o(\Psi(c))+
 \mathsf C\sup_p\int_0^\infty\Pr(M_p>c/2+\delta a)\,da
 \le \mathsf C'\Psi(c).
\]
Taking $z=D(c)$ and using the positive continuous density $U'$ proves
the first line and the lower bound in \eqref{eq:29}.

\subsection{Counting the intervals that can contribute}\label{sec:12.3}

The preliminary tail estimate treats all fine rows alike. Most are
nearly deterministic in surprisal, so it pays to use a different
resolution in each part of the tree. Within each resulting interval we
project onto a boundary of largest variance. This separates the common
Gaussian fluctuation from the small increments that remain.

\begin{samepage}
\begin{cellbound}
Let $\{B_s:s\in J\}$ be a finite centered Gaussian family of standard
deviations at most $v$, with $v$ bounded above and bounded away from
zero. Choose $s_*$ of largest variance. Project off $B_{s_*}$ and
denote the maximum absolute value of the remainders by $Y$. Suppose
\[
 \Pr\{cY>y\}\le K e^{-k y^2}\qquad(y\ge0).
\]
For $x\asymp c$ as $c\to\infty$,
\[
 \begin{aligned}
 \Pr\{\max_{s\in J}|B_s|>x\}&\le \mathsf C\,2\overline\Phi(x/v),\\
 \E(\max_{s\in J}|B_s|-x)_+&\le \mathsf C\,c^{-2}e^{-x^2/(2v^2)} .
 \end{aligned}
\]
In the probability bound $\mathsf C$ may be replaced by $1+o(1)$ if
$cY\to0$ in probability under the same tail bound.
\end{cellbound}
\end{samepage}
\begin{proof}
If the largest variance vanishes, the entire family is zero. Otherwise
Cauchy--Schwarz bounds the regression coefficients in magnitude by one,
so the maximum is bounded
in distribution by $v|Z|+Y$ with $Z$ standard normal independent of
$Y$. The functions $\Pr(v|Z|>t)$ and $\E(v|Z|-t)_+$ have absolute
logarithmic derivatives at most $\mathsf C(1+t_+)$ wherever differentiable.
Indeed for $t\ge1$ they are comparable to
$t^{-1}e^{-t^2/(2v^2)}$ and $t^{-2}e^{-t^2/(2v^2)}$, respectively,
by the substitution above, and their derivatives are given by the
density and tail. For $t\le1$ the bounds are immediate. Replacing
$x$ by $x-Y$ therefore costs a factor at most $\exp(\mathsf C' cY)$.
The assumed tail bounds its expectation and gives uniform integrability
for the last assertion.
\end{proof}

At a node with $q$ rows at its depth and entropy $h$, put
$u=w(h)^{1/4}/q$. A Gaussian node sum has variance at most $\mathsf C u$
by the single-bit estimate \eqref{eq:32} below, which uses only
\eqref{eq:6} and \eqref{eq:10}. At relative depth $j$ the corresponding
bound is $\mathsf C u 2^{-3j/4}$, since the sum of weights grows by
at most the product of the orders. The maximum absolute residual
increment inside this node thus has tail at $y\sqrt u$ at most
$K e^{-k y^2}$. The same proof as for short intervals works with
thresholds proportional to $y\sqrt u\,2^{-j/8}$ and at most $B^j$
nodes. This remains true after any common projection.

For a cut shallower than $t_c$ we first refine to that depth, retaining
every old boundary. Stop as soon as $u\le c^{-2}$, hence by depth $t_c$. At each stopped
node take all prefix boundaries within it, including both endpoints.
After projection off a boundary of largest variance the remainders
are projections of increments from that boundary. The preceding bound
verifies the hypothesis of the Gaussian estimate with $v=\sigma$.
At depth $j<t_c$ the number of nodes still requiring subdivision is at most
\[
 \frac{c}{\sqrt{P_j}}\sum_{|v|=j} w(h_v)^{1/8}
 \le \mathsf C\frac{c W_j}{\sqrt{P_j}}
 \le \mathsf C' W_{t_c}(P_j/P_{t_c})^{\eta_0},
\]
by \eqref{eq:34} and \eqref{eq:9}. The proof of \eqref{eq:34} uses only
the endpoint estimates of Section~\ref{sec:4.3}. Summing this geometric bound gives
$O(W_{t_c})$ stopping nodes. Summing their excess bounds at $x=c/2$
proves the upper bound in \eqref{eq:29}. In particular its prefactor
is $O(c^{-2\eta})$ by the power bound of Section~\ref{sec:4.3}.

\subsection{A finite formula on erasure channels}\label{sec:12.4}

For the repeated binary kernel, the leading term on \emph{every}
$\mathrm{BEC}(\gamma)$, $0<\gamma<1$, can be read from a finite cut.
The issue is that infinitely many prefix constraints may come close
to the largest variance. We first locate all its maximizers and then
show that their neighbors do not change the leading term. The
correlations of individual polarized erasures admit a recursion~\cite{bt}.
We work with prefix ranks. The argument is related to localization at
a variance maximum in Gaussian extreme-value theory~\cite{hkp} and
to the addition of contributions from separated maxima for smooth
processes~\cite{kpp}. We need no smoothness of a limiting process.
All estimates below are on finite cuts and uniform under refinement.

\paragraph{Time measured by regression.}
For a cut of size $p$ let $E$ be the independent erasure indicators,
$H=\sum E_i$ and $f_s$ the rank of the first $s$ rows restricted to
erased columns. Thus $f_s$ is the single-column prefix surprisal.
Here $V=\gamma(1-\gamma)$. The natural measure of distance between
boundaries is the change in their regression coefficients, so we use the clock
\[
 \beta_s=b_{(0,s]}=\Cov(f_s,H)/(pV),\qquad \beta_0=0,\quad\beta_p=1 .
\]
It increases strictly by Section~\ref{sec:11.2} and agrees on common
boundaries of different cuts. Write $v(\beta_s)=\Var B_s$.
Each row erasure indicator is increasing in $E$. Indeed the bit is
unknown just when some vector supported on the erased set annihilates
the preceding rows but pairs to one with this row. The indicators sum
to $H$. Hence every interval count $g=f_t-f_s$ has coordinate
differences in $\{0,1\}$.

For a function $g$ of independent Bernoulli variables of parameter $h$,
expand in products of distinct standardized variables. By orthogonality
the sum of squared coefficients weighted by degree is
$h(1-h)\sum_i\E[(\partial_i g)^2]$, where $\partial_i g$ is the difference
between fixing bit $i$ at one and at zero. This follows by differencing
the expansion in each coordinate. When the differences are zero or one,
the sum equals the covariance of $g$ with the sum of the variables.
It dominates $\Var g$. Applied to physical erasures, this gives
\[
 \Var(B_t-B_s)\le V(\beta_t-\beta_s)(1-\beta_t+\beta_s)\le V/4.
\]
For instance a first kernel $\operatorname{diag}(A,I_2)$, where $A$
is the binary kernel, attains $\sigma^2=V/4$ with any allowed tail.
The first two rows simply count the first two erasures.

\paragraph{Interpolation inside a row.}
Now use only $A$. Fix a row at a coarse cut of size $q$. Its erasure
probability is $h$ and its clock interval is $[l,r]$ of length
$\lambda=r-l$. In a refinement with $m=p/q$ copies of this row,
the erasure flags inside it are the binary transform's erasure flags
on $m$ independent erasures of parameter $h$. Indeed earlier complete
rows can be inverted, and in each column the current bit is known or
fair. The columns are independent before the suffix transform.

Let $g$ be the prefix rank within this row, as a function of those
$m$ flags $E'_i$, and put $H'=\sum_i E'_i$. All $\partial_i g$
have the same mean $d$. To see this, label columns by binary vectors.
Row $i$, indexed from zero, evaluates the square-free monomial with
index set given by the ones of $i$. Translating the labels adds only
proper submonomials, all in earlier rows. This preserves every prefix
row span and acts transitively on columns.

For any statistic $Y_i$ of coarse column $i$ alone, conditioning on
the other columns gives $\Cov(g,Y_i)=d\Cov(E'_i,Y_i)$. Thus $g-dH'$ is orthogonal
after centering to every complete coarse row, including their sum.
Its variance is at most $m h(1-h)d(1-d)/2$. Indeed the degree-weighted
mass of $g$ is $m h(1-h)d$, its degree-one mass is $m h(1-h)d^2$,
and the remaining nonconstant terms have degree at least two.
The corresponding fine boundary has time $\beta=l+d\lambda$.
After normalizing by $\sqrt p$ and removing the regression on $T$,
its residual is the linear interpolation of the two endpoint residuals
plus this orthogonal remainder. The variance of the difference of the
endpoints is $h(1-h)/q-V\lambda^2$. Consequently
\[
 v(\beta)\le (1-d)v(l)+d v(r)
     -d(1-d)\left(\frac{h(1-h)}{2q}-V\lambda^2\right).
\]
These identities use only covariances and thus carry over to the
Gaussian vectors in~\eqref{eq:20}.

\paragraph{A stopping rule for the variance maximum.}
The interpolation bound rules out new interior maximizers once its
subtracted coefficient is positive. We therefore stop at the first cut
at which every row satisfies
\[
 \rho=\frac{q V\lambda^2}{h(1-h)}<\frac12 .
\]
This cut is finite. Starting at $(h,\lambda)=(\gamma,1)$, the two
children have parameters
\[
 (h(2-h),(1-h)\lambda),\qquad (h^2,h\lambda),
\]
by taking the OR and AND of two independent flags and using their
covariances with the sum. Thus $\rho$ is multiplied by
$2(1-h)/(2-h)$ or $2h/(1+h)$, both below one. In $[1/3,2/3]$ both
are at most $4/5$. Outside, the child moving closer to the nearer
endpoint has multiplier at most $1/2$. Always taking the other child
brings $h$ into the middle interval in finitely many steps, without
jumping across it. Thus $\rho\to0$ on every infinite path. If good
cuts did not exist, repeatedly choosing a child with arbitrarily
deep descendants still above or at the threshold would contradict this.

At this cut let $\mathcal P$ be the set of times attaining the largest
variance. By interpolation, all maximizers at all subsequent cuts are
exactly these boundaries, and this largest variance equals $\sigma^2$.
Moreover for some $k>0$,
\[
 v(\beta)\le\sigma^2-k\,\operatorname{dist}(\beta,\mathcal P)
\]
at every boundary. Indeed on each of finitely many rows the subtracted
coefficient is positive. If neither endpoint maximizes, use the strict
gap there. With one maximizing endpoint the linear interpolation already
suffices, and with two use $d(1-d)\ge\min(d,1-d)/2$.

At $\gamma=1/2$ there is a shortcut. The first cut has endpoint
variances $0,1/32,0$. For $a=2\min(\beta,1-\beta)$ the interpolation
bound there gives $v(\beta)\le(3a-a^2)/64$, strictly below $1/32$
off the middle. Thus $\mathcal P=\{1/2\}$. The middle need not win
at other erasure probabilities. At $\gamma=1/4$ the first row of
the four-row cut is the OR of four flags. Its residual variance is
$5427/262144$, greater than the two-row maximum $9/512$.

In fact some $\gamma\in(1/4,1/2)$ has at least two maximizing
prefixes. On any compact subinterval of $(0,1)$ a single cut
suffices throughout, by strictness of the stopping test, continuity,
compactness and persistence under refinement. On that cut all the
prefix variances are polynomials in $\gamma$, since $\beta_s$ is
the mean of the coordinate influences of $f_s$. Hence the set of
maximizing indices can change only at finitely many points where
nonidentical polynomials meet. On the common cut of size $q$ the
prefix ending at row $q/2$ goes from strictly below the maximum
to uniquely maximizing, so a tie must occur.

\paragraph{Fluctuations near each maximizer.}
On a row as above, a left flank ending at a maximizing boundary
consists, after another factor $a$ of refinement, of the last
$1/a$ of that row, where $a$ is a power of two. This flank starts
from an AND of $a$ independent flags. Its parameter and clock length
are $h^a$ and $\lambda h^{a-1}$. For a right flank beginning at a
maximizer use an OR instead, replacing $h$ by $1-h$ in the length
and complementing the resulting parameter.
For any interval inside the left flank, the degree-weighted bound
on the effective flags bounds its normalized variance before regression
by
\[
 \frac{h^a(1-h^a)}{qa}\,
 \frac{\beta_t-\beta_s}{\lambda h^{a-1}}
 \le \frac{h}{q\lambda a}(\beta_t-\beta_s).
\]
Indeed each effective flag contributes the same covariance with its
physical erasure count, so the ratio of clock lengths is the mean
of the coordinate influences of that interval. This follows by the
same conditioning as above without requiring the influences to be equal.
The right flank has the analogous bound with $1-h$. Regression only
decreases variance. Splitting across the boundary costs at most a
factor two by the squared triangle inequality. For any fixed $a$ we
can refine first and the flank lengths are positive. Hence on shrinking
neighborhoods of each maximum the increment variance is $o(1)$ times
clock distance, uniformly in the cut.

An increment variance bound $K|\beta_t-\beta_s|$ on a clock interval
of length $b$ gives a tail at $y\sqrt{Kb}$ bounded by
$\mathsf C e^{-k y^2}$ for its maximum absolute increment, also after
projection. Bisect the interval recursively, retaining one representative
from each occupied cell. At depth $j\ge1$ compare at most $2^j$
representatives to their parents with thresholds proportional to
$y\sqrt{Kb}\,2^{-j/4}$. Their variances are at most $Kb\,2^{1-j}$.
Two chains to the common root suffice for any difference, so the
thresholds on each chain may sum to half the budget. Summing the
normal tails proves the bound as in Section~\ref{sec:12.2}.

\paragraph{Optimizing the loss at the maximizing boundaries.}
Each maximum forces a loss from two tails. We first minimize their sum
on the stopping cut, then show that finer cuts incur no further loss to
leading order. Condition on $T=z-a$, $a\ge0$, with $z$ near $z_0$. At a proper
boundary $0<s<p$ of time $\beta$ write the cumulative allocation as
$d_{0s}=\beta z-c/2+\theta_\beta/c$. Only these shifts are free:
$d_{00}=0$ and $d_{0p}=z$. Every allocation is recovered by taking
successive differences.
The prefix and suffix tests are
\[
 -c/2+\theta_\beta/c-(1-\beta)a\le B_s
                \le c/2+\theta_\beta/c+\beta a.
\]
For $\beta\in\mathcal P$ and a bounded shift $\theta_\beta=\theta$,
the unconditional loss on $T\le z$ from these two tests, divided by
$U'(z)\overline\Phi(c/(2\sigma))/c$, tends uniformly on compact sets to
\[
 \begin{aligned}
 J_\beta(\theta)
 &=\int_0^\infty\left(e^{-(\theta+\beta w)/(2\sigma^2)}
             +e^{(\theta-(1-\beta)w)/(2\sigma^2)}\right)\,dw\\
 &=2\sigma^2\left(\frac{e^{-\theta/(2\sigma^2)}}{\beta}
             +\frac{e^{\theta/(2\sigma^2)}}{1-\beta}\right).
 \end{aligned}
\]
Indeed use $a=w/c$ and the normal tail ratio at
$(c/2+x/c)/\sigma$ relative to $c/(2\sigma)$, which tends to
$e^{-x/(2\sigma^2)}$ and is bounded by a constant times that
exponential for $x$ bounded below. For nonnegative shifts translate the
density in the tail integral; on a bounded negative interval use monotonicity
and the ratio at the left endpoint. The minimum is $4\sigma^2/\sqrt{\beta(1-\beta)}$
at $\theta=\sigma^2\ln((1-\beta)/\beta)$. Unbounded shifts along
a subsequence with $|\theta|\to\infty$ give unbounded normalized
loss. For $0\le w\le1$ and $|\theta|\ge M>1$, the larger tail is at
least $\overline\Phi((c/2+(1-M)/c)/\sigma)$. First let $c$ tend to
infinity and then let $M$ tend to infinity.

Two distinct maximizing residuals cannot be perfectly correlated
with either sign. Otherwise $f_s-\beta_s H$ and $f_t-\beta_t H$
at the finite cut would agree up to sign and an additive constant.
An empty erasure pattern forces the constant to be zero. A singleton
gives distinct positive values $1-\beta_s,1-\beta_t$ because the
first row contains only ones. Thus joint failures at distinct maxima
for bounded shifts are exponentially smaller than the single tails.
Indeed one of the signed sums must exceed $c-O(1/c)$ and its variance
is strictly below $4\sigma^2$. Any sequence with bounded normalized loss
has bounded shifts at every maximum by the preceding tail test.
Inclusion-exclusion through pairs
therefore gives the sum of the minima as a lower bound on the limiting
normalized loss. This applies to the infimum over allocations by
taking allocations within $o(\overline\Phi(c/(2\sigma))/c)$ of
the infimum at the fixed cut.

\paragraph{Attainment under refinement.}
On every refinement of the stopping cut, give each \emph{proper} boundary
the optimal shift of its nearest maximizing time, breaking distance ties
arbitrarily. The endpoint allocations remain fixed as above. The shifts
are uniformly bounded. For an internal interval $0<s<t<p$ to fail we need
\[
 B_t-B_s>c+(\theta_{\beta_t}-\theta_{\beta_s})/c+(\beta_t-\beta_s)a
             \ge c-O(1/c).
\]
The variances of such differences are uniformly below $4\sigma^2$.
Away from neighborhoods of the maxima at least one endpoint has a
strict variance gap. Within the neighborhoods use the increment
bound and the strict bound at each pair of distinct maximizing times;
near the same maximum both increments have arbitrarily small variance.
Consequently the probability of any internal failure is
$O(\exp(-(1/(8\sigma^2)+\delta)c^2))$ for some $\delta>0$.
To see this, reserve a small fixed fraction of $c$ for two endpoint
increments. Partition the clock into sufficiently short cells and
test one representative per cell. The strict variance gap suffices
for the finitely many pairs of representatives, and the increment
tail above handles the reserved fraction. The mesh is fixed after this
fraction is chosen, independently of the refinement.

Around each maximizing time partition the region assigned to it
into cells of length $c^{-2}$ on each side, shortening the last
cell if necessary. For cell $j\ge0$ counted from the maximum use
$v^2=\max(\sigma^2/2,\sigma^2-kj/c^2)$ in the Gaussian estimate of
Section~\ref{sec:12.3}. Its projected remainders have the required
tail by the increment estimate. Since occupied indices satisfy $j\le c^2+1$,
even the clipped bound gives $1/v^2-1/\sigma^2\ge k_0 j/c^2$ for some
$k_0>0$ and large $c$. For $c/3\le x\le c$ the probability
of an absolute excess over $x$ on this cell is at most
$\mathsf C e^{-k'j}\overline\Phi(x/\sigma)$ by the normal tail bounds.

For $a=w/c$ with fixed $w\ge0$, combine the first $J$ cells on
both sides of each maximum into one neighborhood. Its projected
remainder satisfies $cY\to0$ in probability for fixed $J$ by the
improved flank estimate. All regression coefficients on the maximizing
residual are in $[0,1]$ for large $c$, by the small increment variance
and maximality. The probability of a \emph{one-sided} excess at
$x\asymp c$ there is at most $(1+o(1))\overline\Phi(x/\sigma)$.
Indeed on $Y<x$ it is bounded conditionally by
$\overline\Phi((x-Y)/\sigma)$, and $\Pr(Y\ge x)$ is negligible.
The expectation is controlled by uniform integrability as in Section~\ref{sec:12.3}.
The two thresholds differ from their values at the maximum by
$O(Jw/c^3)$. The remaining cells together cost at most
$\mathsf C e^{-k'J}\overline\Phi(c/(2\sigma))$.
For fixed $w,J$ we take the upper limit as $c\to\infty$ uniformly over
refinements of the stopping cut, and only then let $J\to\infty$.

For integration, in fixed small neighborhoods the times and their
complements are bounded below by some $0<\delta'<1/4$. Thus the cell
sum at $x=c/2-O(1/c)+\delta'a$ suffices for $0\le a\le c$. Dividing by
$\overline\Phi(c/(2\sigma))$ gives a bound $\mathsf C e^{-k''w}$.
For $a>c$ use monotonicity at $a=c$ and integrate against the density
of $T$; after normalization this costs $O(c e^{-k''c^2})$. Outside those
neighborhoods the cell sum even at $a=0$ is exponentially smaller, as is
the internal error. Thus the same integrable bound in $w$ controls the
nearby cells on every refinement. Dominated convergence for the upper
bounds gives the matching estimate after taking the supremum of losses.
Hence
\[
 U(z)-F(c,z)\sim U'(z)\frac{\overline\Phi(c/(2\sigma))}{c}
                   \sum_{\beta\in\mathcal P}\min_\theta J_\beta(\theta)
\]
uniformly near $z_0$. Substitute $z=D(c)$ and use
$\overline\Phi(y)\sim e^{-y^2/2}/(y\sqrt{2\pi})$ to obtain the
formula in Theorem~\ref{th:5}.\hfill$\square$

\section{Matching orders below the transition}\label{sec:13}

A single tilt of bounded size in \eqref{eq:7} tests a constant number of
standard deviations. With many central rows the same column argument tolerates
a tilt growing as the square root of the logarithm of the row count. That
growth changes the correct cut. For the matching upper bound we stop charging
below low-uncertainty nodes. A partial interval in such a node costs little
even when it contains many decisions.

\begin{theorem}[Two-sided order below the transition]\label{th:6}
Put
\[
 \ell_+=\max\{\ell,\ln(eN)\},\quad
 \lambda=\ln(e+N/\ell_+^2),\quad M=\ell_+^2/\lambda,
\]
and use the largest available suffix $m_0\le M$, with cut $p_0=P_{t_0}=N/m_0$.
For $N/\ell_+^2$ sufficiently large and either success criterion, we have
\begin{equation}\label{eq:31}
 N\Delta_{\mathrm{st}}\ \ge\ N\Delta_{\mathrm{dyn}}\ \ge\ c_1 \ell_+ W_{t_0},
 \qquad
 N\Delta_{\mathrm{dyn}}\ \le\ c_2 \ell_+ W_{t_0}
       \quad\text{if }\ell\ge A_0\ln(eN).
\end{equation}
Here $A_0$ is sufficiently large, and the constants depend only on the initial
channel, $B$ and $\epsilon$. The lower bound applies even to SC. In
the matching range the dynamic rate gap is therefore comparable to $\lambda a_{t_0}/\ell$.
This result allows schedules chosen afresh at each length. There is no additional
power of a logarithm hidden in the comparison.
\end{theorem}

\subsection{Amplifying the converse}\label{sec:13.1}

To make the tilted tests decisive we need longer rows than at the nominal
cut, but only by a bounded factor. For a large constant $K$ to be fixed
below, let $m\ge K M$ be the smallest suffix meeting this bound. Then
$K M\le m\le BK M$ and, with $p=N/m$, $\ln p/\lambda\to1$ uniformly as $N/\ell_+^2\to\infty$
for fixed $K$. By \eqref{eq:9} and \eqref{eq:12} we have $d_0\ge 2W_t\ge 2W_0p^{1/2+\eta_0}$
eligible rows with a fixed $v>0$. In \eqref{eq:7} take
\[
 b=\gamma\sqrt{\ln p},\qquad H=p^{\eta_0/2},
 \qquad q=bv/4,\qquad 9\gamma^2<\eta_0/2.
\]
With $\gamma>0$ fixed first, we can make $K$ sufficiently large. Since $\ell_+\ge\ln(eN)$,
we have $b\le\sqrt m$, $q\sqrt m\ge8\ell_+$ and $9b^2\le (\ln 2)q\sqrt m/4$
once $N/\ell_+^2$ is large. Indeed $q\sqrt m/\ell_+$ is bounded below by
a constant times $\gamma v\sqrt K$, and $\ln p\le \ell_+$. The first term
in \eqref{eq:7} now tends to zero as $1/\ln p$, the second exponentially
in $q\sqrt m$, and the third and fourth tend to zero by the choice of $\gamma,H$.
The second alternative tends to zero by the same central count. Hence any
fixed positive success requires deficit greater than $d_0q\sqrt m/4$. By
\eqref{eq:9}, changing the suffix by a bounded factor changes $W_t$ by at
most that factor. This proves the first half of \eqref{eq:31}. Stopping the
products is important here because the rows need not be independent.

\subsection{An endpoint-sensitive concentration estimate}\label{sec:13.2}

An estimate in terms of length alone would charge almost deterministic
nodes as much as central ones. For a single binary surprisal $X$ of mean
$h$, set $Y=X-h$. Uniformly over all such laws,
\begin{equation}\label{eq:32}
 \E|Y|\le \mathsf C\sqrt{w(h)},\qquad
 \E[Y^2 e^{\delta |Y|}]\le \mathsf C w(h)^{1/4}
\end{equation}
for a fixed $\delta>0$. For $h\le1/2$ use $\E|Y|\le2h$. At the other end,
condition on the smaller posterior probability $a\le1/2$. The conditional
expectation of $(X-1)_+$ is $a\log(1/(2a))\le(1-2a)/(2\ln2)$ by $\ln x\le x-1$.
The identity $\E|X-1|=1-h+2\E(X-1)_+$ and \eqref{eq:10} give the first
bound. The second follows from
Cauchy--Schwarz with $|Y|^{1/2}$ and $|Y|^{3/2}e^{\delta|Y|}$, then the exponential
tail in \eqref{eq:6} with $2\delta<\ln2$.

Taylor's inequality $e^v\le1+v+v^2 e^{|v|}/2$ gives $\E e^{\theta Y}\le\exp(\mathsf C\theta^2 w(h)^{1/4})$
for $0\le\theta\le\delta$. For a complete node of length $s$, multiply the
independent bounds and use Markov with $\theta=\min(\delta,\sqrt{u/(\mathsf C s w(h)^{1/4})})$.
With an absolute constant $\mathsf C'$ this gives
\begin{equation}\label{eq:33}
 \Pr\{S_v-sh>\mathsf C'(\sqrt{su}\,w(h)^{1/8}+u)\}\le e^{-u},\qquad u\ge1.
\end{equation}
The deterministic endpoint cases follow directly. Section~\ref{sec:4.3} also gives
\begin{equation}\label{eq:34}
 \sum_{|v|=j}w(h_v)^{1/8}\le \mathsf C W_j .
\end{equation}
Indeed take its tail exponent $a'\le1/8$ for both endpoints, use $w\le x$
in each tail and use a fixed multiple of $w$ on the compact remainder.

\subsection{Allocating checks on a stopped tree}\label{sec:13.3}

For a branch stopped above the cut, the stopping rule ensures that the
child's share of its parent's charge covers the whole child's deviation.
A partial child at either end of the interval still needs a separate bound.
Fix any cut $p=P_t$ of suffix length $m$ with $m\ge u_0:=\ln(ep)$. We establish the implication
\begin{equation}\label{eq:35}
 \ell\ge C_3\sqrt{m u_0}\quad\Longrightarrow\quad
 N\Delta_{\mathrm{dyn}}^{\mathrm{word}}\le C_4\sqrt{m u_0}\,W_t.
\end{equation}
The constants may depend on the fixed target.

Starting at the root, stop a branch as soon as $s=m$ or $s w(h)^{1/4}<u_0$.
Call a node \emph{internal} if its children are visited. In addition to the leaf
entropies, charge every internal node
\[
 A\sqrt{s u_0}\,w(h)^{1/8}
\]
evenly to its leaves. This is at least $A u_0$, since $s w(h)^{1/4}\ge u_0$.
Summing these extra charges over \emph{all} depths by \eqref{eq:34}, \eqref{eq:9}
gives at most
\begin{equation}\label{eq:36}
 \mathsf C A\sqrt{m u_0}\,W_t\sum_{j<t}(P_j/p)^{\eta_0}
 \le \mathsf C' A\sqrt{m u_0}\,W_t.
\end{equation}
The factor $\eta_0>0$ removes the depth loss.

For this allocation we need three simultaneous bounds. Let $x=\lceil\log(64N^3/\epsilon)\rceil$.
With probability at least $1-\epsilon/2$ all of the following hold, with
a sufficiently large constant $\mathsf C$.

\begin{enumerate}
\item Every node at or above the cut satisfies $S_v-sh\le \mathsf C(\sqrt{s u_0}\,w(h)^{1/8}+u_0)$.
This follows from \eqref{eq:33} with $u=C_0 u_0$ over at most $2p$ nodes.
In particular an internal node pays its deviation for $A$ large enough.
\item Every interval $I$ satisfies $S_I\le |I|+x$. The interval argument
in the proof of \eqref{eq:15} alone costs at most $N^2 2^{-x}\le\epsilon/(64N)$
in failure probability. Here
$x\le \mathsf C\sqrt{m u_0}$ since $\ln N=\ln p+\ln m$, $u_0\le m$ and $\ln m\le \mathsf C\sqrt m$.
\item Within each row of length $m$, every subinterval has upper deviation
at most $\mathsf C\sqrt{m u_0}$. To verify this, at relative depth $j\ge0$
below the cut let $s_j$ be the common length. Apply \eqref{eq:33} with $u=C_0(u_0+j)$
to all nodes while $s_j>u_0+j$. The failure probabilities sum to at most
$\sum_{j\ge0}p B^j e^{-C_0(u_0+j)}$. We fix $C_0$ so that this sum and
the bound $2p e^{-C_0 u_0}$ in item 1 are each at most $\epsilon/8$. Each
such node has upper deviation at most $\mathsf C\sqrt{m2^{-j}(u_0+j)}$.

At the first depth with $s_j\le u_0+j$, stop decomposing. There are at most
two partial boundary nodes there and at most $2B$ whole nodes per depth in
a maximal interval decomposition. Bound the pieces at the stopping depth
by their length plus $x$ using item 2. Since $j\le\log m$ there, this costs
$O_B(u_0+\log m+x)$. The preceding geometric sum is $O_B(\sqrt{m u_0})$.
This proves item 3, also when the stopping depth is zero.
\end{enumerate}

For a node stopped early by $s w(h)^{1/4}<u_0$, any subinterval has upper
deviation at most $\mathsf C\sqrt{m u_0}$ as well. If $h\le1/2$, $sh<2u_0$
and item 1 bounds the \emph{whole} surprisal by $O(u_0)$ because $\sqrt{s u_0}\,w^{1/8}<u_0$.
Nonnegativity of each surprisal now suffices. If $h>1/2$, the missing entropy
$s(1-h)<2u_0$ bounds the missing entropy of any part, and item 2 suffices.

To account for \emph{whole} stopping nodes, decompose the interval in the
stopped tree. Each complete internal node is covered by its own charge. A whole
node stopped above the cut has deviation at most $2\mathsf C u_0$ by item
1 and is covered by its share of its parent's charge, at least $A u_0/B$.
The decomposed pieces are disjoint, so no part of a charge is needed twice.

Whole nodes stopped at the cut itself have deviation at most $\mathsf C\sqrt{m u_0}$
by item 3 and there are at most $2B$ maximal ones, since they all have the
same depth. The two partial stopping nodes cost at most $\mathsf C\sqrt{m u_0}$
each by the subinterval estimates. If the root itself is stopped use the
same subinterval estimate once. Thus on the simultaneous event \emph{every
interval} is covered by its charge plus $\mathsf C'\sqrt{m u_0}$. The fourth
root in the stopping test makes both terms in \eqref{eq:33} at most of
order $u_0$ at an early stop.

Apply the capped cumulative rounding rule in Section~\ref{sec:5.2}. Up to
the last information position in any interval beginning with information
one loses at most one unit. Item 2 handles the frozen tail with loss at most
$x$. Thus $Q=\mathsf C'\sqrt{m u_0}+1+x$ suffices, and converting the last
$\lceil Q+x\rceil$ information bits handles terminal discrepancies. Equation \eqref{eq:13}
applies with slack $x$, and \eqref{eq:36} absorbs the terminal cost since $W_t\ge W_0>0$.
This proves \eqref{eq:35}.

For the upper bound of \eqref{eq:31} take the largest suffix $m\le \kappa M$
with a fixed sufficiently small $\kappa>0$. For fixed $\kappa$ and large
$N/\ell_+^2$, $u_0/\lambda\to1$ as above. With $\ell_+=\ell\ge A_0\ln(eN)$,
choosing $A_0$ sufficiently large after $\kappa$ gives $m\ge u_0$ and $C_3\sqrt{m u_0}\le\ell$.
Now \eqref{eq:35} applies and $W_t$ is comparable to $W_{t_0}$ by \eqref{eq:9}.
This proves Theorem~\ref{th:6}.\hfill$\square$

\subsection{The small-width end of the transition curve}\label{sec:13.4}

We can now approach the transition from below without interchanging
the blocklength and width limits. For an infinite schedule and $0<c<1$ put $\lambda_c=\ln(e+c^{-2})$ and take
the first cut $p(c)=P_{j(c)}\ge c^{-2}\lambda_c$. Then as $c\downarrow0$,
\begin{equation}\label{eq:37}
 D(c)\asymp c W_{j(c)},\qquad D(c)-c\asymp c W_{j(c)}.
\end{equation}
Indeed fix $c$ sufficiently small, take $\ell=\log\lfloor 2^{c\sqrt N}\rfloor$
and send $N\to\infty$. All constants in \eqref{eq:31} are uniform once $N/\ell_+^2$
exceeds a fixed threshold. The cut $p_0$ differs from $p(c)$ by a bounded
factor, even at a jump, so \eqref{eq:9}, \eqref{eq:22}, \eqref{eq:31} give
\eqref{eq:37}. By \eqref{eq:9} this diverges at least as a constant times
$c^{-2\eta_0}\lambda_c^{1/2+\eta_0}$. The word centering in \eqref{eq:22}
exceeds $z_0$ at every finite positive $c$ by \eqref{eq:30} and diverges
as $c$ tends to zero. The list centering need not exceed $z_0$.
If the exponent $\alpha_j$ tends to $\alpha$, then
$D(c)=c^{-(1-2\alpha)+o(1)}$.

In particular, for a fixed target in $(0,1)$ and a fixed schedule, word dispersion
is attained by dynamic SCL if and only if $\ell/\sqrt N\to\infty$. Sufficiency
is \eqref{eq:18}. Otherwise take a bounded convergent subsequence of ratios.
If the limit is positive apply \eqref{eq:22}, \eqref{eq:30}. If it is zero,
\eqref{eq:31} and \eqref{eq:9} give $N\Delta/\sqrt N\ge \mathsf C\sqrt\lambda\,p_0^{\eta_0}\to\infty$.
The necessity also holds for static codes. No sufficiency claim is made for
them.

\section{Reliability counts from ordered partial distances}\label{sec:14}

For small lists a central row count alone can miss a growing factor. A channel
that has left the central window may need several more steps to become reliable
enough for an entire block. We count those steps using the \emph{ordered
partial distances} $d_{k,i}$ of Section~\ref{sec:4.2} at level $k$, including
all multiplicities. For a path $i_{j+1},\ldots,i_t$ let
\[
 D_{j:r}=\prod_{j<k\le r}d_{k,i_k},\qquad
 S_{j:t}^*=\sum_{r=j+1}^t D_{j:r}^{-1},\qquad
 n_{j:t}(x)=\#\{\text{suffix paths}:D_{j:t}\le x\}.
\]
An empty product is one. For $x\ge1$ introduce
\begin{equation}\label{eq:38}
 H_t^*(x)=\sum_{j=0}^t W_j n_{j:t}(x),\qquad
 U_t(x)=\sum_{|v|=t,\ y_v\le x}(1-h_v),\qquad y_v=-\ln z_v.
\end{equation}
Here $z_v$ is the Bhattacharyya parameter. We also use the same capacity
sum $U_t(x)$ for $0\le x<1$. The count is finite, using the
actual kernel at every step. In particular $n_{j:t}(x)$ can be calculated
by conditioning on the next distance and dividing the threshold by that distance.
We use $H_t^*$ only for this count, unrelated to the prefix means in Section~\ref{sec:8}.

\begin{theorem}[Reliability counting]\label{th:7}
Fix $Y_*>0$. For all sufficiently large $x$ and $t$, uniformly over the schedules,
\begin{equation}\label{eq:39}
 H_t^*(x)\asymp \#\{v:|v|=t,\ Y_*\le y_v\le x\}\asymp U_t(x).
\end{equation}
The minimum depth for the count in the middle depends only on $Y_*$, $B$ and
the initial channel. The comparison $U_t(x)\asymp H_t^*(x)$ holds also at
shorter depths for sufficiently large $x$. Consequently for either optimized
SC class, on all the channels of Section~\ref{sec:1},
\begin{equation}\label{eq:40}
 N\Delta(1)\asymp H_n^*(\ln(eN)).
\end{equation}
\end{theorem}

\subsection{Growth and summation inequalities}\label{sec:14.1}

There are two ways to increase the count: relax the product threshold
or let paths run one level longer. The cost of the first change and
the gain from the second will both be uniform in the schedule.
Write $D_k$ for the number of distance-one children at level $k$, distinct
from a path product with two indices. Equations \eqref{eq:9}, \eqref{eq:11}
and the contraction of $a_j$ in Section~\ref{sec:4.3} imply
\[
 \sum_{i=0}^j W_i\prod_{i<k\le j}D_k\le \mathsf C W_j,\qquad
 W_j\le(1-\kappa)l_j W_{j-1}.
\]
The first bound is a geometric sum since $D_k/(D_k+\delta)$ is uniformly
below one. In a path counted at $2x$, either all distances are one or the
first larger distance at level $k$ leaves a suffix of product at most $x$.
Summing over starting indices up to $k-1$ by the first bound gives
\begin{equation}\label{eq:41}
 H_t^*(2x)\le \mathsf C H_t^*(x),\qquad H_t^*(1)\asymp W_t .
\end{equation}
In particular increasing $x$ by a factor $a\ge1$ costs at most $\mathsf C a^{\mathsf C'}$,
and fixed factors can be removed in either direction while the arguments
stay at least one.

There is also a uniform $\tau>0$ such that
\begin{equation}\label{eq:42}
 (1+\tau)H_{t-1}^*(x)\le H_t^*(x)\le 2B H_{t-1}^*(x)\quad(x\ge1).
\end{equation}
The upper bound uses all possible last symbols and $W_t\le B W_{t-1}$. For
$x\ge B$ use a distance-one last symbol and a different last symbol contributing
at least $H_{t-1}^*(x/B)$, then \eqref{eq:41}. For $1\le x<B$ add $W_t$ to
the contribution of a distance-one symbol and use \eqref{eq:41}, \eqref{eq:9}.

The product predicts how fast reliability grows, but each step can lose
a bounded amount. After division by the running product these losses
accumulate as the sum of reciprocal partial products. For
any starting depth $a\le t$ let $H_{a,t}^*(x)$ denote \eqref{eq:38} with
only $j\ge a$ included. For all sufficiently large fixed integers $r$,
\begin{equation}\label{eq:43}
 \sum_{j=a}^t W_j\sum_{D_{j:t}\le x}(1+S_{j:t}^*)^r\le C_r H_{a,t}^*(x).
\end{equation}
Indeed choose $r$ so that $\sum_i d_{k,i}^{-r}\le D_k+\delta/2$ at every
level. The $r$-th moment sum for the term $1/D_{j:j+s}$ alone, zero on paths
shorter than $s$, is at most
\[
 \sum_{j=a}^{t-s} W_j\prod_{k=j+1}^{j+s}(D_k+\delta/2)\ n_{j+s:t}(x)
 \le \mathsf C\theta^s H_{a,t}^*(x),\qquad \theta<1.
\]
Here we dropped the product restriction on just the first $s$ factors
and applied \eqref{eq:11} to that whole segment.
The triangle inequality in the weighted $r$-norm and the geometric sum give
\eqref{eq:43}. The constants are independent of $a$. This estimate allows
arbitrarily long stretches of distance one.

\subsection{Upper bound and a construction with disjoint paths}\label{sec:14.2}

The upper estimate counts a path at its first backward crossing of the
threshold. For the reverse estimate we will arrange that the crossing
identifies where the suffix began. The one-step overlap bounds give
$d y-K\le y'\le d y$ for a common $K$. Iteration along a suffix yields
\begin{equation}\label{eq:44}
 D_{j:t}(y_j-K S_{j:t}^*)\le y_t\le D_{j:t}y_j .
\end{equation}
Section~\ref{sec:4.4} implies $U_j(v)\le \mathsf C(1+v)^s W_j$ for every
$v\ge0$. Indeed, use $g_0$ on its support, and elsewhere $h\ge z^2$ bounds
capacity by a constant times $w$. We may use this rough estimate at earlier
depths.

For any fixed $Y>0$ the total capacity with $y_t\le Y$ is at most $e^{2Y} W_t$.
To bound the remaining contribution from $Y<y_t\le x$, split at the last
entry from $y\le Y$ to $y>Y$, or use starting depth zero if there is no entry.
At an entry step $k$, $Y<y_k\le BY$ and the number of such nodes is $O_Y(W_k)$
by \eqref{eq:10}. At depth zero count at most $W_0^{-1}W_0$. If the suffix
after that point has product at most $x$, these contributions sum to at most
$\mathsf C H_t^*(x)$.

Otherwise, scanning this suffix backwards, there is a first crossing $D_{j:t}\le x<D_{j-1:t}$.
Here $y_{j-1}>Y$ and \eqref{eq:44} implies $y_{j-1}\le1+K(1+S_{j:t}^*)$.
Its count is at most $U_{j-1}(1+K(1+S_{j:t}^*))/(1-e^{-Y})$, since $h\le z$.
Count this prefix only by the crossing $j$ and suffix, without summing over
earlier entries. There are at most $B$ choices at $j$. The rough estimate,
$W_{j-1}\le W_j$ and \eqref{eq:43} with $r\ge s$ prove $U_t(x)\le \mathsf C H_t^*(x)$.
The same argument bounds the count in \eqref{eq:39} using $Y=Y_*/2$.

For a lower bound it is important that many proposed suffixes can actually
be used at once. Fix a preparation length $a$ to be chosen below and $t\ge a$.
At threshold $v\ge1$, retain all suffixes counted from $j=a$. For $j>a$ retain
only those satisfying
\[
 D_{j:t}\le v<d_j^{\max}D_{j:t},\qquad d_j^{\max}=\max_i d_{j,i}.
\]
The retained weight, counting a suffix from $j$ with weight $W_j$, is at
least $\kappa H_{a,t}^*(v)$. Indeed each discarded suffix from $j>a$ admits
\emph{all} $l_j$ one-step extensions backwards, each counted at $j-1$, and
$W_j\le(1-\kappa)l_j W_{j-1}$. This charging is injective among extensions,
including their starting depth. By \eqref{eq:43} we can further require $S_{j:t}^*\le M$
for a sufficiently large fixed $M$, retaining at least $\kappa H_{a,t}^*(v)/2$.
Uniformity in the starting depth lets us fix $M$ before $a$.

For each such suffix, start with every central node of \eqref{eq:12} at depth
$j-a$. Follow a power child for $a-1$ steps and at level $j$ a fixed child
of maximum distance. At depth $j$ we can guarantee
\[
 Y_*+KM\le y_j\le Y_1
\]
for fixed $a,Y_1$, since central $y$ is bounded above and away from zero
by \eqref{eq:10}, power children multiply it by at least two, and the last
step obeys \eqref{eq:44}. There are at least $2B^{-a}W_j$ choices of the
central node. By \eqref{eq:44} the resulting leaves have $Y_*\le y_t\le Y_1 v$.
They are distinct, since the backwards crossing of $v$ is exactly $j$ for
$j>a$, and for $j=a$ there is no such crossing above level $a$ when scanning
back through levels $t,\ldots,a+1$. Within a group the initial node and suffix
are recoverable from the path.

Finally $H_t^*(v)\le C_a H_{a,t}^*(v)$, by dropping the first at most $a$
symbols from paths starting earlier and using $W_j\le W_a$ for $j<a$. With
$Y_1\ge1$ and $v=x/Y_1$, doubling in \eqref{eq:41} absorbs the fixed change
of threshold. This proves \eqref{eq:39},
since each constructed leaf has capacity at least $1-e^{-Y_*}$. Finitely
many shorter schedules are covered for the capacity comparison by increasing
the threshold until $U_t(x)=P_t C>0$ and adjusting the constants.

\subsection{Application to SC}\label{sec:14.3}

The SC deficit is the capacity lost on omitted leaves less the entropy
retained on selected leaves. Section~\ref{sec:4.4} together with \eqref{eq:39}
and \eqref{eq:41} gives the upper bound by omitting only leaves with
$z>N^{-4}$. For the lower bound,
let $I$ be the set of information positions. With $L=1$, \eqref{eq:3} on
the singleton intervals and \eqref{eq:5} imply $\sum_{i\in I}h_i\le C_\epsilon\sqrt N$.
Indeed if this sum is $H>0$ then success is at most $64N/H^2+2^{-H/2}$ by
Chebyshev. Each selected leaf with $y_i\le\xi\ln N$ has $h_i\ge N^{-2\xi}$,
so at most $C_\epsilon N^{1/2+2\xi}$ such leaves are selected. The deficit
is the omitted capacity minus the sum of selected entropies. Taking $0<2\xi<\eta_0$
proves the lower bound from \eqref{eq:39}, \eqref{eq:41}, \eqref{eq:9}, since
$H_n^*\ge W_n$. This argument permits dynamic SC.\hfill$\square$

\section{Matching bounds for small lists}\label{sec:15}

A small list can hold the prefixes of a Hamming ball around a hard
decision. SCL, however, ranks prefixes globally and need not retain that
ball. We use it only to bound the probability that a posterior ranking
misses the truth. In the converse, a change of measure makes a whole row
uniform, so no ranking can favor the transmitted string.

\begin{theorem}[Small lists]\label{th:8}
Fix a channel as in Section~\ref{sec:1} and a constant $A>0$. For $0\le\ell\le A\ln(eN)$ put
\[
 b=\max(1,\lfloor\ell\rfloor),\qquad x=\max(1,\ln(eN)/b).
\]
Take the smallest suffix $m\ge b$ with cut $P_t=N/m$. For all sufficiently large $N$, uniformly over the allowed schedules and widths,
both success criteria satisfy
\begin{equation}\label{eq:45}
 c b H_t^*(x)\le N\Delta_{\mathrm{dyn}}\le \mathsf C b H_t^*(x),\qquad
 N\Delta_{\mathrm{st}}\ge c b H_t^*(x).
\end{equation}
The constants and the minimum length depend only on the channel, $B$, $\epsilon$
and $A$. Together with \eqref{eq:31} this gives matching bounds up to constants
for dynamic codes throughout $\ell=o(\sqrt N)$. The upper bound uses uniform ties. The lower bound permits optimal causal ties.
\end{theorem}

\subsection{Local error correction and global list ranking}\label{sec:15.1}

At $L=1$ the claim is \eqref{eq:40}. Otherwise $b=\lfloor\ell\rfloor\ge1$.
The local code must fit both the list budget for a partial row and the
check budget for a completed one. At a node
of length $s\ge m$ put $J_s=1+\ln(s/b)$ and call the node reliable if
\[
 y=-\ln z_v\ge128 x J_s .
\]
We stop at the first reliable node or at size $m$, freezing every position
at unreliable stops. At a reliable stop we use a linear code in the $s$
bits before the suffix transform of
minimum distance greater than $2r$, where $r=\lfloor b/(16J_s)\rfloor$. The
Hamming ball of radius $r$ has size at most $2^b$. Indeed for $1\le k\le s$,
\[
 \ln\sum_{i=0}^k \binom{s}{i}\le k\ln(e s/k)
\]
by weighting terms by $(k/s)^i$ and using $(1+k/s)^s\le e^k$. The right side
increases with $k$ and at $b/(16J_s)$ is at most $(1+\ln16)b/16<b\ln2$, since
$\ln(16J)/J$ decreases for $J\ge1$. The zero-radius case is immediate.

At most $2b$ linear checks suffice for this minimum distance. The ball of radius $2r$
is contained in the sum of two balls of radius $r$. Sample $2b$ rows
independently and uniformly, allowing linear dependence. Each fixed
nonzero vector belongs to the kernel with probability $2^{-2b}$.
The expected number of nonzero vectors in the ball that belong to the
kernel is therefore less than one. Some matrix has no such vector, and
retaining a row basis leaves its kernel unchanged. The resulting code
may be the zero code. After the suffix transform we eliminate the
equations on their latest nonzero indices. Clearing the other pivots makes each pivot an
offset plus a linear form in earlier information bits. These are local dynamic
checks and the resulting affine code has the required distance for every
offset.

With the true earlier nodes supplied, use the unconstrained binary MAP
estimate for each of the $s$ pre-suffix bits, breaking ties deterministically.
In the fair experiment the hard-decision
errors are independent across columns by \eqref{eq:4}, with probability at
most $z_v/2$ each. This independence is unconditional over the true past
and observations, which split into independent columns; we do not condition
on success at earlier nodes. With $k=r+1>b/(16J_s)$
the probability of more than $r$ errors is at most
\[
 (e s z_v/k)^k\le\exp(-6 b x)\le(eN)^{-6}.
\]
Indeed $\ln(e s/k)\le J_s+\ln(16J_s)\le4J_s$, so the logarithm of the
bound is at most $-124kxJ_s<-6bx$. When there are at most $r$
errors, the true pre-suffix vector belongs to the ball about the hard decisions.
At a completed node it is the unique point of the ball satisfying the revealed
checks. At an unfinished node, mapping the whole ball through the suffix
and taking its current prefixes produces at most $2^b$ candidates and uses
no future offsets.

The comparison with \emph{ordinary SCL} is at a fixed stage, even when
earlier wrong paths have positive score. An auxiliary decoder reconstructs
each completed stop in succession by its unique ball point, using its offsets.
At the current stop it restricts the prefix list to the checks already
revealed. If reconstruction fails it returns the empty list. An entirely frozen
stop is read directly through the current position. On the event of all the
true-past error bounds this procedure covers the truth. At the end it gives
one word. The failure probability at any fixed stage is at most $N(eN)^{-6}$
by induction and a union bound.

Given outputs and revealed offsets, the posterior on compatible prefixes
is proportional to the unconstrained score, by the fair-vector experiment.
Hence the global top $L$ among \emph{all} compatible prefixes has at most
this mean miss probability, and at the end the global best word has the same
error bound.

To pass from this global ranking to SCL, we assign independent continuous
priorities to all prefixes at each stage and restrict them to break SCL
ties. If the truth is in the
global top $L$ and was present at the previous stage, it survives the restricted
ranking. For the final single choice use a fresh ordering on ties, also coupled
to a global best choice. A union bound gives word error at most $(N+1)N(eN)^{-6}$.
This argument requires no bound on the likelihood of a rare wrong bit and
no monotonicity of a fixed code's error in the width. It works for any actual
$L\ge2^b$.

At depth $t$ the unreliable stops lose at most $m U_t(128xJ_m)$ in capacity,
bounded by $\mathsf C b H_t^*(x)$ by \eqref{eq:39}, \eqref{eq:41} and $m\le Bb$
(enlarge the argument to the fixed threshold if necessary). A reliable stop
at depth $j>0$ has capacity at least $1/2$, and its parent was unreliable.
Hence the number of such stops at depth $j$ is at most
\[
 2B U_{j-1}(128x J_{N/P_{j-1}})\le \mathsf C (1+t-j)^{\mathsf C'} H_{j-1}^*(x).
\]
Here conservation bounds the number by the total capacity of the possible
parents times $2B$, and $N/P_{j-1}\le b B^{t-j+2}$. Equation \eqref{eq:42}
sums this polynomial times a geometric sequence to $O(b H_t^*(x))$ in checks.
A reliable root would cost $O(b)$, also covered by \eqref{eq:42}. Subtracting
the node entropy from the check count can only improve this upper bound on
deficit. This proves achievability.

\subsection{A change of measure that makes a row uniform}\label{sec:15.2}

On erasures, a rare event can make every bit in a row unknown. A noisy posterior
need never equal $1/2$. The following change of measure produces conditional
uniformity while keeping the aggregate variance under control. Merely tilting
by surprisal can concentrate on the less likely bit instead.

In one column let $a_i=P(\widetilde U_i=1\mid \widetilde U_{<i},Y)$, let $P_i$ be the probability
of the realized bit given that past and the outputs, and put
\[
 Q_i=\frac{h_2(a_i)}{2P_i}.
\]
Set $Q_i=0$ at deterministic posteriors. Its conditional mean is $h_2(a_i)$,
the same as the surprisal $X_i$. Its conditional second moment is $h_2(a_i)^2/[4a_i(1-a_i)]\le1$
in the interior by the pointwise bound in \eqref{eq:10}, and zero at the
ends. The differences $Q_i-X_i$ are martingale differences for the filtration
starting with the observations and revealing the ordered bits. Thus, for
fixed $0\le c_i\le H$,
\begin{equation}\label{eq:46}
 \Var\Big(\sum_i c_i Q_i\Big)\le \mathsf C p H^2.
\end{equation}
Indeed \eqref{eq:5} controls the surprisal sum, and orthogonality and \eqref{eq:6}
bound the squared norm of the difference sum by $20pH^2$. As in \eqref{eq:5}
the weights can be chosen using previous independent columns.

Fix $K\ge16$ so that $2^{-K/8}<1-\epsilon$, then choose $0<\xi<\eta_0/(64BK)$.
Let $m'\ge K b$ be the smallest such suffix, with depth $t'$ and $p'=P_{t'}$.
Since $m'\le BKb=O(\ln N)$, this depth tends to infinity uniformly.
First suppose $x$ exceeds a sufficiently large constant so $x=\ln(eN)/b$
and \eqref{eq:39} applies at $\xi x$ with $Y_*=\ln4$. By \eqref{eq:39}, \eqref{eq:41}
there are
\[
 d_0\ge c H_{t'}^*(x)\ge c W_0 (p')^{1/2+\eta_0}
\]
rows with $\ln4\le y_i\le\xi x$. By \eqref{eq:10} their capacities are at
least $3/4$ and $h_i\ge e^{-2\xi x}$. Call a row crowded if it contains at
least $m'/4$ information bits.

For each crowded chosen row put $T_{ij}=\prod_{k=1}^j (Q_{ik}/h_i)$, and
$T_i=T_{i,m'}$. The mean is one. Independence gives
\[
 \E T_i^2\le h_i^{-2m'}\le(eN)^{4\xi BK}.
\]
Under density $T_i$, conditional on all observations and earlier complete
rows, the row is exactly uniform on the support of the tilted conditioning
law. Indeed each bit value has the same unnormalized column mass
$h_2(a_i)/(2h_i)$ after cancellation of $P_i$; deterministic posteriors
have zero tilted weight. The suffix bijection preserves uniformity.
Earlier offsets are fixed by the earlier rows. If $k_i$ positions carry
information, there are $2^{m'-k_i}$ new offset strings and at most $L$
retained row strings per offset string for each fixed decoder seed. Consequently
\[
 \E[T_i \ind_G]\le 2^{\ell-m'/4}\le 2^{-m'/8},
\]
since $\ell<2b$. This is a multiplicative test of a rare ambiguity. It avoids
subtracting a probability slack larger than the event being tested.

If the set $A$ of crowded chosen rows has size at least $d_0/2$, stop each
product on first reaching $H=N^{\eta_0/2}$ or at its last column. Just as
in Section~\ref{sec:3} the stopped means are one, and the extra cost in the
last display is at most $(eN)^{4\xi BK}/H$ per row. The variance of their
sum is at most $\mathsf C m'p'H^2 e^{4\xi x}$ by \eqref{eq:46} on each column:
the coefficient of $Q_{ij}-h_i$ before stopping is the preceding product
divided by $h_i$, and is zero after a hit. It is predictable and bounded by
$H/\min h_i$. Therefore
\[
 \Pr(G)\le 2^{-K/8}+ (eN)^{4\xi BK}/H+
          \mathsf C\sqrt N H e^{2\xi x}/d_0=2^{-K/8}+o(1).
\]
For the last step use $m'=O(\ln N)$, $x\le\ln(eN)$ and the choice of $\xi$.
By the initial choice of $K$ this is eventually below $1-\epsilon$.

Otherwise remove the $g\ge d_0/2$ uncrowded rows. Their deficits are at least
$m'/2$ each. If the total deficit is at most $d_0m'/16$, the complementary
runs have mean surprisal exceeding their frozen count plus $(g+1)\ell$ by
at least
\[
 g m'/2-d_0m'/16-(g+1)m'/8\ge d_0m'/16
\]
for $d_0\ge2$. This margin is much larger than $\sqrt N$, so \eqref{eq:5},
Chebyshev and \eqref{eq:3} force success tending to zero. This proves the
lower bound for large $x$, using \eqref{eq:42} to compare $t'$ with $t$.

If $x$ is bounded by the fixed threshold, then $b\asymp\ln(eN)$, the nominal
suffix in \eqref{eq:31} is comparable to $b$, and $H_t^*(x)\asymp W_t$ by
\eqref{eq:41}. The lower bound of \eqref{eq:31} proves \eqref{eq:45} in this
remaining range.\hfill$\square$

\subsection{When does an unbounded list help?}\label{sec:15.3}

At the scale of ratios, the answer differs from the power threshold of Section~\ref{sec:6}.
For every channel in Section~\ref{sec:1} and fixed $0<\epsilon<1$,
\begin{equation}\label{eq:47}
 \frac{\Delta_{\mathrm{dyn}}^{\mathrm{word}}(L_N)}{\Delta_{\mathrm{st}}(1)}\longrightarrow0
 \quad\Longleftrightarrow\quad L_N\longrightarrow\infty.
\end{equation}
For bounded widths the suffix has bounded size and its depth differs from
$n$ by a bounded amount. Thus \eqref{eq:40}--\eqref{eq:42} and \eqref{eq:45}
give the lower comparison with SC for both classes and the upper comparison
for dynamic checks. For the static upper bound, the set of leaves with
$z_i\le N^{-4}$ in Section~\ref{sec:4.4} has word error at most $N^{-2}$
at \emph{every} width. Its deficit in bits is at most the omitted capacity,
bounded by $U_n(4\ln N)=O(H_n^*(\ln(eN)))$ by \eqref{eq:39} and \eqref{eq:41}.
This proves comparability without assuming monotonicity of SCL. The lower
comparison alone proves necessity on any bounded subsequence.

For sufficiency, a random suffix typically multiplies reliability by less
than its full length. To turn this into a gain in the count we first
need a lower bound on growth in the threshold. Write $R=\ln(eN)$.
For $P_t\ge N^{1/2}$ and $1\le v\le R$, the $j=0$ term
of $H_t^*(v)$ is $o(W_t)$ uniformly. Indeed, by the choice of $r$ in \eqref{eq:43}
it is at most $W_0 R^r\prod_{k=1}^t(D_k+\delta/2)\le \mathsf C R^r\theta^t W_t$.
Prepending all possible symbols to each suffix from $j\ge1$ gives distinct
terms counted at $Bv$, with total weight at least $(H_t^*(v)-o(W_t))/(1-\kappa)$.
Since $H_t^*(v)\ge W_t$, for all sufficiently large $N$ the gain at each
such step is at least a fixed factor $a>1$. Thus with $\nu=\ln a/\ln B>0$,
\begin{equation}\label{eq:48}
 H_t^*(v')\ge \mathsf C^{-1}(v'/v)^\nu H_t^*(v)\qquad(1\le v\le v'\le R) .
\end{equation}
Indeed we can iterate $\lfloor\log_B(v'/v)\rfloor$ times and use monotonicity.

For $1\le b\le AR$ as in \eqref{eq:45}, take a uniform path on the
suffix of size $m$ and set $D=D_{t:n}$ and $x=\max(1,R/b)$. Appending
suffixes to the paths counted at depth $t$ gives
\[
 H_n^*(R)\ge m\,\E[\ind_{\{D\le R\}} H_t^*(R/D)] ,
\]
where the integrand is taken as zero for $D>R$. For $D\le R$ the ratio
$(R/D)/x$ is at least $\min(1,1/A)b/D$ and $D\le m\le Bb$.
Thus \eqref{eq:48}, or doubling \eqref{eq:41} for ratios below one,
gives a lower bound $c(b/D)^\nu H_t^*(x)$ on the count in the expectation.
At level $k$ the expected log distance is at most $(1-1/l_k)\ln l_k$:
at least one child has distance one and no distance exceeds $l_k$.
Thus $\E\ln D\le(1-1/B)\ln m$ and Jensen gives $\E D^{-\nu}\ge m^{-\nu(1-1/B)}$.
The discarded expectation is at most $R^{-\nu}$, a fraction
$O_{A,B}(R^{-\nu/B})$ of this lower bound since $m\le BA R$. We obtain
\begin{equation}\label{eq:49}
 H_n^*(R)\ge c\,m b^\nu \E[D^{-\nu}] H_t^*(x)
            \ge c' b^{1+\nu/B} H_t^*(x).
\end{equation}
In particular \eqref{eq:40} and \eqref{eq:45} give $r_N=O(b^{-\nu/B})$.
The first bound in \eqref{eq:49} also retains the exact distance moment
$\prod_{k=t+1}^n(l_k^{-1}\sum_i d_{k,i}^{-\nu})$ of the chosen suffix.

For $\ell\ge R$, use the construction of Section~\ref{sec:15.1} with $b=\lfloor R\rfloor$.
The global list comparison there works at every larger width. For the lower
side the normal converse of Section~\ref{sec:8} bounds the word deficit below
by $-O(\sqrt N)$ at every fixed target, negligible against \eqref{eq:40},
\eqref{eq:9}. This proves \eqref{eq:47}.

\section{Saturation for a list of final words}\label{sec:16}

With a terminal list there is no single-winner test. The width allowance
survives on the whole block, until the dimension reaches the blocklength.
For $\ell/\sqrt N\to\infty$ and any fixed target,
\begin{equation}\label{eq:50}
 N\Delta_{\mathrm{dyn}}^{\mathrm{list}}
 =\max\{-N(1-C),\ -\ell+z_0\sqrt N\}+o(\sqrt N).
\end{equation}
The lower bound follows from \eqref{eq:3} on the whole block with the list term, the
one-dimensional replacement argument of Section~\ref{sec:11.1} and $k\le N$.
Here $H_j=\E S_{[1,j]}$ and $R=\max_I|S_I-\E S_I|$ again denote the prefix
means and the \emph{random} maximum of Section~\ref{sec:8}, not the logarithm
used in Section~\ref{sec:15.3}. For the upper bound fix $z>z_0$, take
$x=\lceil5\log N\rceil$ and set
\[
 f=\max(0,\lceil H_N-\ell+z\sqrt N\rceil),\quad
 F(j)=\min\{f,\max(0,\lfloor H_j\rfloor-b_N)\},
\]
with the integer $b_N$ of Section~\ref{sec:8}. Since
$\ell-b_N-z\sqrt N\to\infty$, eventually $F(N)=f$, and increments are
zero or one. On $R\le b_N$ every prefix discrepancy is nonnegative. Until
the frozen count reaches $f$, it is at most $2b_N+1$. Thereafter the discrepancy
is nondecreasing because the frozen count is constant. Thus if $S_{[1,N]}\le H_N+z\sqrt N-x$,
the terminal discrepancy is at most $\ell-x$, even when $f=0$. Every
interval is a difference of prefix discrepancies, and $2b_N+1\le\ell-x$
eventually. Equations \eqref{eq:13} for lists and \eqref{eq:25}, with the
normal limit, now give the upper bound. The positive part is 1-Lipschitz,
so decreasing $z$ to $z_0$ proves \eqref{eq:50} even if the maximizing branch
changes with $N$. Saturation corresponds to the full-rate choice $k=N$.

\section{Limits of static freezing}\label{sec:17}

Static freezing restricts which checks can resolve a local ambiguity.
For the binary kernel we examine what happens if each node must correct
errors on its own. For kernels with independent components a different
obstruction survives even with unrestricted word decoding.

\subsection{Requiring local correction}

Theorem~\ref{th:8} permits a local code to be chosen before transforming
its equations into causal constraints. This choice cannot simply be implemented
by selecting static information indices, even for the binary \Ar{} kernel.

\begin{proposition}[Static local correction]\label{th:9}
Use only the binary kernel, and the stopping criterion of Section~\ref{sec:15.1}
for any $1\le b\le A\ln(eN)$. Freeze all unreliable stops. If at each reliable
stop a static suffix code corrects \emph{every} pattern of up to $r=\lfloor b/(16J_s)\rfloor$
hard errors, then every selected leaf has
\[
 -\ln z_{\mathrm{leaf}}\ge 7\ln(eN).
\]
Consequently this family pays at least a constant times the optimal SC deficit
in bits. This holds regardless of the decoder used after the information
set has been so restricted.
\end{proposition}

\begin{proof}
Local correction imposes a distance constraint on every selected bit:
changing it alone in a static suffix gives an actual codeword difference.
The two inverse-kernel columns have weights $1,2$, equal to the
ordered partial distances. Tensoring shows that the difference has weight
exactly the suffix product $D$. Unique correction of the radius-$r$ ball
implies $D\ge2r+1\ge b/(16J_s)$ since otherwise two balls intersect. Among
the $\log s$ binary factors there are $\log(s/D)$ distance-one steps. In
\eqref{eq:44} these contribute at most one each to $S^*$, and the doubling
steps contribute at most $\sum_{k\ge1}2^{-k}=1$. We may take $K=\ln2$ in
the binary one-step overlap bound because the parity overlap is at most twice
its parent by $\sqrt{a^2+b^2-a^2 b^2}\le a+b$, and the other child squares
it. Thus
\[
 K S^*\le\ln(2s/D)\le\ln(32(s/b)J_s)\le 5J_s .
\]
It follows that $y_{\mathrm{leaf}}\ge D(128xJ_s-5J_s)\ge 7bx\ge7\ln(eN)$.
All capacity counted in $U_n(\ln(eN))$ is omitted, whereas the selected entropies
sum to at most $N(eN)^{-7}$. Apply \eqref{eq:39}--\eqref{eq:41}.
\end{proof}

This rules out a specific extension of the proof even when $b$ diverges arbitrarily
slowly. Actual static SCL can leave a node with several plausible strings
and use subsequent observations of frozen positions to eliminate them. Proposition~\ref{th:9}
imposes local unique correction and gives no lower bound of SC order on those
more general strategies.

\subsection{The cost of independent components}\label{sec:17.2}

A different obstruction persists even if the decoder sees every offset
in advance and can search all words. At level $j$, suppose row and
column permutations put $A_j$ in block diagonal form with block sizes
$r_{j,1},\ldots,r_{j,d_j}$. Allow the trivial choice $d_j=1$. Write
\[
 g=\#\{j:d_j>1\},\qquad
 \Lambda_j=\sum_{i=1}^{d_j}\sqrt{r_{j,i}},\qquad
 S=\prod_{j=1}^n\Lambda_j .
\]
The product transform splits into components indexed by sequences
$\alpha=(i_1,\ldots,i_n)$, of sizes $s_\alpha=\prod_j r_{j,i_j}$.
Thus $S=\sum_\alpha\sqrt{s_\alpha}$. Each component's share of this
square-root cost will also set the scale of its error probability. Write
\[
 \pi_\alpha=\sqrt{s_\alpha}/S,\qquad
 R_\alpha=\ln(1/\pi_\alpha),\qquad
 \mathcal H=\sum_\alpha\pi_\alpha R_\alpha .
\]
Checks are confined to components if each uses only information positions
of its own component. Permutations identify the components, but do not
change the reveal order inherited by each one.

\begin{splitbound}
Suppose $g\to\infty$. For any fixed error target in $(0,1)$ the
minimum word deficit $NC-k$ with checks confined to components and
unrestricted word decoding in the fair-offset experiment is
\[
 (1+o(1)) S\sqrt{2 V\mathcal H},\qquad \mathcal H\asymp g .
\]
The lower bound holds in particular for static SCL at every width.
The matching construction uses dynamic checks within components.
\end{splitbound}

\begin{proof}
We first show that the small components carry negligible weight. Under
$\pi$ the indices are independent with probabilities
$\sqrt{r_{j,i}}/\Lambda_j$. Each split level contributes a uniformly
bounded and uniformly positive summand to $R_\alpha$, by bounded orders.
Thus $R_\alpha\asymp g$ uniformly and its variance under $\pi$ is
$O(g)$. Hence $\E_\pi\sqrt{R_\alpha}\sim\sqrt{\mathcal H}$, using
$|\sqrt x-1|\le|x-1|$ for $x=R_\alpha/\mathcal H$.
Also $\ln s_\alpha$ has mean at least $a n$ and variance $O(n)$ for
some $a>0$, since polarization forces some block of size at least two
at every level. By Chebyshev the components with $s_\alpha<g^2$
have $\pi$-mass $O(1/n)$. On this set $s_\alpha\le g\sqrt{s_\alpha}$, so
even freezing all their positions costs at most $O(S g/n)=o(S\sqrt g)$.

\paragraph{The error scale of one component.}
For one component $\alpha$ write $s=s_\alpha$, $R=R_\alpha$,
$D_*=\sqrt{2VsR}$. Let $Z_s$ be the sum of $s$ centered physical
surprisals. For any fixed $b>0$, uniformly for $s\ge g^2$,
\[
 \Pr(Z_s\ge bD_*)=\exp\bigl(-(b^2+o(1))R\bigr).
\]
For the coding moderate-deviation regime see Altu\u{g} and
Wagner~\cite{aw}. Here we give the calculation for the fair-input
sum. The one-use cumulant generating function is
$\psi(t)=\ln\E e^{tZ_1}=Vt^2/2+O(t^3)$ with two corresponding derivative expansions
by the exponential tail in Section~\ref{sec:2.1}. The choice
$t=bD_* /(sV)$ gives the upper estimate by exponential Markov. For the reverse
bound fix $\delta>0$ and use density $\exp(t Z_s-s\psi(t))$ with
$t=(b+\delta)D_* /(sV)$. The tilted mean is
$(b+\delta+o(1))D_*$ and the variance is $O(s)$, since $R/s\to0$
uniformly. Thus $[bD_*,(b+2\delta)D_*]$ has tilted probability tending
to one. Multiply by $\exp(-t(b+2\delta)D_*+s\psi(t))$ and then let
$\delta\downarrow0$ to obtain the lower bound.

\paragraph{Component errors under a common target.}
The optimal whole-word success is the product of the component MAP
successes. Indeed both the joint observation law (including the offsets)
and the conditional message law factor. Thus each component error
$e_\alpha$ is at most $\epsilon$ and $\sum_\alpha e_\alpha\le
-\ln(1-\epsilon)$. Write $D_\alpha=s_\alpha C-k_\alpha$. Counting one
winner per offset string as in \eqref{eq:3} gives
\[
 e_\alpha\ge \Pr(Z_s\ge D_\alpha+x)-2^{-x}\qquad (x>0).
\]
In particular $D_\alpha\ge-C_\epsilon\sqrt{s_\alpha}$ by Chebyshev.
Fix $0<\delta<1/2$. Where $s\ge g^2$ and $D_\alpha\le(1-2\delta)D_*$,
use $x=\delta D_*$. The moderate-deviation estimate with $b=1-\delta$
gives $e_\alpha/\pi_\alpha\to\infty$ uniformly, since $D_*/R\to\infty$.
Hence these components have $\pi$-mass $o(1)$. Together with the small
components they contribute $o(S\sqrt g)$ to the sum of the $D_*$
and at worst $-O_\epsilon(S)$ to the actual deficit. Sum over the rest
and use $\sum_\alpha\sqrt{2V s_\alpha R_\alpha}\sim S\sqrt{2V\mathcal H}$.

\paragraph{Check allocation within components.}
For $s\ge g^2$ place $f=\lceil s(1-C)+(1+2\delta)D_*\rceil$ checks
at the end of the component in its original decision order.
Eventually $f<s$ uniformly. The coefficients on
the first $s-f$ bits of the component are independent and fair. Each rival with a different
message passes all $f$ checks with probability $2^{-f}$ conditional
on the truth and outputs, as in Section~\ref{sec:5.1}. At most
$2^{s(1-C)+Z_s}$ full strings score as high as the truth. Thus the
mean component error is at most
\[
 \Pr(Z_s\ge(1+\delta)D_*)+2^{-\delta D_*}=o(\pi_\alpha)
\]
uniformly. The union bound tends to zero, so one choice of checks
suffices. The small components are frozen as above. Since the unit
rounding cost per component sums to at most $S$, letting
$\delta\downarrow0$ gives the claimed equivalent.
\end{proof}

Since $S\ge\sqrt N$, even arbitrarily slow divergence of the number
of split levels precludes a bounded normalized static word gap.
For instance, repeat $\operatorname{diag}(A,1)$ with the binary
kernel $A$. Then $g=n$ and $S=(1+\sqrt2)^n$.
At $\ell=N^{1/4+o(1)}$ the dynamic deficit is at most
$N^{3/4+o(1)}$ by \eqref{eq:1}, whereas $1+\sqrt2>3^{3/4}$.
Thus the two optimized word gaps differ by a power even at the
same width. The argument does not apply to the unsplit binary kernel.

\section{Schedules chosen separately at each length}\label{sec:18}

At fixed positive normalized width a sufficiently long common prefix
determines the transition curve to any prescribed accuracy. This lets us
use \eqref{eq:22} even when the schedules do not stabilize. For
the finite schedule at length $N$, append \emph{any} allowed infinite tail
and denote its curve by $D_N$. For $c_N=\ell/\sqrt N$ in a fixed compact
subinterval of $(0,\infty)$,
\begin{equation}\label{eq:51}
 \sqrt N\,\Delta_{\mathrm{dyn}}^{\mathrm{word}}=D_N(c_N)+o(1),\qquad
 \sqrt N\,\Delta_{\mathrm{dyn}}^{\mathrm{list}}=D_N(c_N)-c_N+o(1).
\end{equation}
The errors tend to zero uniformly over schedules and tails. The formula allows
the answer to vary with the initial kernels.

Indeed from any sequence with $N\to\infty$ we may select a subsequence with
$c_N\to c$ and each fixed prefix eventually constant, by nested subsequences
over finite alphabets and taking a diagonal. Write $F_\infty,D_\infty$ for
the limiting schedule. For fixed $z$ the extended schedules' functions $F$
at $(c_N,z)$ have upper limit at most $F_\infty(c,z)$ by testing any common
finite prefix and using fixed-cut continuity. Equation \eqref{eq:26} gives
a lower limit at least $F_\infty(c-4r,z-4r)-C_B q^{-1/4}/r$ for each such
cut $q$ and $0<4r<c$. Letting $q$ grow along the limit schedule and then
$r$ decrease to zero proves convergence at each fixed $z$. By strict
increase, testing at $D_\infty(c)\pm\eta$ for any $\eta>0$ brackets the
inverses at $u$. The operational proof of \eqref{eq:22}
applies along this same subsequence.

A sequence violating uniformity would retain its violation along a subsequence
of this kind, which proves \eqref{eq:51}. The same extraction in the necessity
argument following \eqref{eq:37} shows that the word dispersion criterion
holds even without stabilization.

In particular, if $c_N\to c\in(0,\infty)$, then
\[
 \liminf_{N\to\infty}(\sqrt N\,\Delta_{\mathrm{dyn}}^{\mathrm{word}}-z_0)>0.
\]
The whole-block word converse bounds the penalty below. If the claim
failed, a subsequence with penalty tending to a finite nonpositive limit
would have a further subsequence with a stabilized prefix at every
depth. This contradicts the strict inequality in Theorem~\ref{th:4}
for the resulting schedule. For $B\ge4$ two limits can occur even on
$\mathrm{BEC}(1/2)$ at lengths $2^n$. Alternate the binary schedule
with a first kernel $\operatorname{diag}(A,I_2)$ followed by binary
kernels. By Section~\ref{sec:12.4} their logarithmic penalty exponents
are $-4$ and $-2$, so for every sufficiently large fixed $c$ the two
subsequential limits differ.

\section*{Scope of the computational checks}
The accompanying program uses integer and rational arithmetic.
It compares direct prefix decoding with the interval recursion on
four-bit erasure examples, compares tie rules and prefix ranks,
checks the packing identity at dyadic
widths, and reproduces the noisy probabilities in Section~\ref{sec:9}.
It also tests covariance and cut identities, changes of measure,
rounding, component sizes and suffix counts on finite families. For example, it
checks the erasure covariance law at four probabilities for every
invertible binary matrix of order three. For the repeated binary kernel
at half erasure, the program compares the OR and AND recursion with rank
elimination for every erasure pattern through length 16. It checks the
clock, the variance maximum and a weaker bound on increments near the
maximizing prefix in Section~\ref{sec:12.4}. A separate covariance recursion
tests interval inequalities at half erasure through length 256, and
interpolation and the stopping rule at eight erasure probabilities through
length 64. The uniform estimates, Gaussian optimization and limiting
constants rest on the proofs, not on these finite calculations.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}